\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,array,siunitx,microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{ink2}{HTML}{5C5C5C}
\definecolor{hair}{HTML}{CFCFCF}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00A383}
\definecolor{cgold}{HTML}{B07A00}
\usepackage[colorlinks=true,linkcolor=cblue!65!black,citecolor=cblue!65!black,urlcolor=cblue!65!black]{hyperref}
\makeatletter
\renewcommand*\l@section[2]{\ifnum\c@tocdepth>\z@\addpenalty{-\@highpenalty}\addvspace{0.9em}%
  \setlength\@tempdima{1.8em}\begingroup\bfseries\parindent\z@\hyphenpenalty\@M\rightskip\@pnumwidth plus 5em\parfillskip-\@pnumwidth
  \leavevmode\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\renewcommand*\l@subsection[2]{\ifnum\c@tocdepth>\@ne\begingroup\setlength\@tempdima{2.3em}%
  \parindent\z@\leftskip1.8em\hyphenpenalty\@M\rightskip2.2em plus 5em\parfillskip-2.2em\relax
  \leavevmode\advance\leftskip\@tempdima\hskip-\@tempdima\relax#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\makeatother
\tikzset{
  >={Stealth[length=4.5pt,width=3.6pt]},
  axis/.style={ink2,line width=0.5pt,->},
  guide/.style={hair,line width=0.5pt},
  curve/.style={line width=1.1pt,line cap=round},
  lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt},
  note/.style={font=\footnotesize,text=ink2,inner sep=1.5pt},
  dot/.style={circle,fill=#1,draw=white,line width=0.5pt,inner sep=1.5pt},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Bf}{\mathsf{B}}
\newcounter{algoline}

\newcommand{\cW}{\mathcal{W}}
\newcommand{\cK}{\mathcal{K}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\cS}{\mathbb{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\opn}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\nuc}[1]{\lVert #1\rVert_{*}}
\newcommand{\Fro}[1]{\lVert #1\rVert_{F}}
\newtheorem*{theorem*}{Theorem}

\title{How Many Matrix Factorizations Does a Long Step Need?}
\author{Xiaoyu Li\thanks{xiaoyulics@gmail.com}}
\date{January 2027}
\begin{document}
\maketitle

\begin{abstract}
An interior-point method spends most of its time on factorizations of a matrix that depends on the current point. A short step decreases the path parameter by a factor $1-\Theta(1/\sqrt\nu)$, where $\nu$ is the parameter of the barrier, and needs one factorization. A companion paper shows that a long step, which halves the path parameter, needs only $O(\log\log\nu)$ factorizations for every self-concordant barrier, with $O(\nu)$ cheap iterations that reuse each of them. If $O(\sqrt\nu)$ iterations per factorization sufficed with $O(\log\log\nu)$ factorizations per halving, semidefinite programs with $m=\Theta(n^2)$ constraints on matrices of order $n$ could be solved in time $m^{9/4+o(1)}$ without maintaining an inverse. We show that they do not suffice.

For the method of the companion paper, with any rule that chooses the next point between the smallest and the largest value seen in each coordinate, there are linear programs on which $T$ iterations per factorization require $\Omega(\min\{\sqrt s,s/\log n\})$ factorizations, where $s=\Theta((n/\max\{T,n^{1/3}\})^{1/2})$; at $T=\Theta(\sqrt n)$ this is $\Omega(n^{1/8})$. The obstruction is a chain of weakly coupled sites along which a change of the centre travels $O(\log n)$ sites per factorization. Other choices of factorizations do not help: for every deterministic algorithm that accesses the constraints only through projections in chosen metrics, products with the constraint map and its adjoint, and solves with the normal matrix, $F$ metrics and $Q\ge\sqrt n$ queries leave the scale of the new centre undetermined up to a factor $\Omega(n^2)$ unless $F=\Omega(\max\{n^2/Q^3,n^{2/3}/Q^{5/6}\})$. So a constant number of metrics needs $\Omega(n^{4/5})$ queries, and $O(\sqrt n)$ queries need $\Omega(\sqrt n)$ metrics, as many as short steps use.

On the positive side, a scale prediction of width $n^{1/2-\eta}$ gives a long step with $O(1/\eta)$ factorizations and $\sqrt n$ iterations each, and the hard instances of all our lower bounds are solved by algorithms that read the input, read factorizations, learn a small invariant algebra, or use random probes.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{Factorizations and cheap iterations}

Many problems of optimization can be written as
\begin{equation}\label{eq:cp}
\min\big\{\ip cx:\ \cA x=b,\ x\in K\big\},
\end{equation}
with a closed convex cone $K$ and a linear map $\cA$ onto $\R^m$. In a linear program (LP) $K$ is the orthant $\R^n_+$, and in a semidefinite program (SDP) it is the cone $\cS^n_+$ of positive semidefinite matrices of order $n$. Interior-point methods use a self-concordant barrier $\varphi$ of $K$ with parameter $\nu$ \cite{NN94}; for the orthant and for $\cS^n_+$ the standard barriers $-\sum_i\log x_i$ and $-\log\det X$ have $\nu=n$. For $\tau>0$ the \emph{$\tau$-centre} $x_\tau$ minimizes $\ip cx+\tau\varphi(x)$ on the feasible set, and the method follows these centres while $\tau$ decreases to $0$.

The expensive operation is a \emph{factorization}. A Newton step at the point $x$ solves a linear system with the normal matrix $\cA\nabla^2\varphi(x)^{-1}\cA^*$, which has to be formed and factorized anew whenever $x$ changes. A \emph{short step} decreases $\tau$ by the factor $1-\Theta(1/\sqrt\nu)$ and needs one Newton step, so a constant-factor decrease of $\tau$ costs $\Theta(\sqrt\nu)$ factorizations. A \emph{long step} halves $\tau$. Classically it takes $O(\nu)$ Newton steps \cite[Proposition~3.2.5]{NN94}, but a factorization can be reused: a \emph{cheap iteration} solves a linear system with an already factorized matrix, multiplies a few vectors by $\cA$ and $\cA^*$, and evaluates one proximal map of the barrier, which for SDPs is an eigenvalue decomposition. The question is how many factorizations a long step needs when cheap iterations are allowed, and how many cheap iterations each factorization must serve.

For linear programs Jiang, Kyng and Z\"ocklein \cite{JKZ26} and Song \cite{Song26} showed independently that logarithmically many matrix inversions suffice, with steps that decrease $\tau$ by a constant factor. The companion paper \cite{2701.long-steps-self-concordant-barriers} extends the count to every self-concordant barrier. In its \emph{frame method} a \emph{frame} is a point $d$ in the interior of $K$ together with the factorization of $\cA\nabla^2\varphi(d)^{-1}\cA^*$; in the metric of $d$ the target centre is the fixed point of a nonexpansive map $N$, one evaluation of $N$ is a cheap iteration, and the next frame is the point that Halpern's iteration \cite{Halpern67,Lieder21} reaches after $T$ evaluations. A halving of $\tau$ takes $O(\log\log\nu)$ frames with $T=O(\nu)$ iterations in each of them. With steps $\tau'=\tau/(1+1/J)$ the companion paper also reaches $\sqrt\nu$ iterations per frame, but with $\nu^{1/4}\log\log\nu$ frames per halving.

\paragraph{The question.} Do $T=O(\sqrt\nu)$ iterations per frame suffice with $O(\log\log\nu)$, or even $O(1)$, frames per halving? For SDPs with $m=\Theta(n^2)$ constraints and the matrix multiplication exponent $\omega=\frac94$ \cite{OpenAI26ub,OpenAI26eq}, one factorization of the normal matrix costs $m^{\omega}=m^{9/4}$ operations and one cheap iteration costs $O(m^2)$, so $\sqrt n=m^{1/4}$ iterations per frame would cost as much as the factorization itself. A positive answer would give a deterministic method with the running time $m^{9/4+o(1)}$ of the fastest short-step method \cite{HJSTZ22}, without maintaining the inverse of the normal matrix.

\subsection{Results}

The answer is negative, and the obstruction is information: a frame method cannot learn the scale of the new centre fast enough. \autoref{tab:results} summarizes the results. All lower bounds concern a single halving that starts at the exact old centre; a method that is correct from every start near the old centre is also correct from this one. We state the bounds for the normalized programs of \autoref{sec:prelim}, with the old centre $\one$ or $I$ at parameter $2$ and the new parameter $1$.

\begin{table}[t]
\caption{Lower bounds and the ways around them. Here $n$ is the dimension ($\nu=n$), $T$ the number of iterations per frame, $F$ the number of distinct metrics, $Q$ the number of queries, and the width $w$ of a prediction $C$ means $C\preceq X_*\preceq wC$; $0<\eta\le\frac12$ is fixed.}\label{tab:results}
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
setting & budget & result & where\\
\midrule
frame method of \cite{2701.long-steps-self-concordant-barriers}, any interval rule & $T$ iterations per frame, $L=\lceil8\max\{T,n^{1/3}\}\rceil$, $s=\lfloor\sqrt{n/(1024L)}\rfloor$ & $\Omega(\min\{\sqrt s,s/\log n\})$ frames; $\Omega(s/\log n)$ if each update factor lies in $[\frac1n,n]$; $T=\Theta(\sqrt n)$: $\Omega(n^{1/8})$ and $\Omega(n^{1/4}/\log n)$; $\lfloor\sqrt{n/1024}\rfloor$ iterations in total for every $T$ & \autoref{thm:frames}, \autoref{prop:exact}\\
\addlinespace
black-box SDP: projections in chosen metrics, products, adjoints, solves & $F$ metrics, $Q\ge\sqrt n$ queries & width $10^{-12}n^2$ unless $F=\Omega(\max\{n^2/Q^3,\,n^{2/3}/Q^{5/6}\})$; $F=O(1)$ needs $Q=\Omega(n^{4/5})$; $Q=O(\sqrt n)$ needs $\Theta(\sqrt n)$ metrics & \autoref{thm:tradeoff}, \autoref{cor:budgets}, \autoref{prop:solves}\\
\addlinespace
black-box LP, old projection & fewer than $cn^{2/3}$ products & width greater than $\sqrt n$ & \autoref{thm:lp}\\
\addlinespace
old-centre derivatives, LP & all orders below $2^{\lfloor\sqrt{n/4096}\rfloor-2}$ & width $\Omega(n^2)$, which needs no derivatives & \autoref{thm:deriv}\\
\midrule
what escapes & a prediction of width $w\le n^{1/2-\eta}$ & $\lceil2/\eta\rceil$ frames with $T=\lceil\sqrt n\,\rceil$ & \autoref{thm:box}\\
 & the chain of \autoref{sec:frames} & explicit prediction of width $12$ & \autoref{prop:chainbox}\\
 & one old projection & two-sided certificate & \autoref{prop:cert}\\
 & invariant algebra of dimension $O(\sqrt n)$ & width $1.03$ from old projections & \autoref{prop:jordan}\\
 & explicit input, $\dim\cU\le n$ & one elimination, width $1.03$ & \autoref{prop:smallkernel}\\
 & readable factorizations & exact reconstruction of $\cA$ & \autoref{thm:densefactors}\\
 & random probes & learn $\cU$ with $O(\dim\cU)$ queries & \autoref{prop:random}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The frame method.} In \autoref{sec:frames} we fix the method of \cite{2701.long-steps-self-concordant-barriers} and allow any \emph{interval rule} for the change of frame: each coordinate of the next frame may be any value between the smallest and the largest value that this coordinate takes at the points of the frame, including the frame itself. This covers the last iterate, the best iterate, damping, and coordinatewise clipping. Inside a frame we allow convex combinations of earlier states and fresh images of $N$, and intermediate targets.

\begin{theorem*}[informal version of \autoref{thm:frames}]
For all large $n$ and $1\le T\le n$ there is a rational LP halving on which every interval rule needs $\Omega(\min\{\sqrt s,s/\log n\})$ frames of $T$ iterations, with $s=\lfloor\sqrt{n/(1024L)}\rfloor$ and $L=\lceil8\max\{T,n^{1/3}\}\rceil$. If every update factor lies in $[1/n,n]$, it needs $\Omega(s/\log n)$ frames.
\end{theorem*}

At $T=\Theta(\sqrt n)$ this is $\Omega(n^{1/8})$ frames, and $\Omega(n^{1/4}/\log n)$ under the cap, which contains the clipping of update factors to $[(2T)^{-1/2},(2T)^{1/2}]$. A second family (\autoref{prop:exact}) needs $\lfloor\sqrt{n/1024}\rfloor$ iterations in total, so $\Omega(\sqrt n/T)$ frames for every $T$. Both families embed into SDPs as diagonal matrices. So the frame method does not give $\widetilde O(\sqrt\nu)$ iterations with $O(\log\log\nu)$ frames.

\paragraph{Black-box algorithms.} Could another choice of frames succeed? In \autoref{sec:oracle} the constraints are hidden. An algorithm may ask for the projection of any matrix $Y$ onto the scaled direction space $H\cU H$ for any metric $H\succ0$; one query of this kind is one cheap iteration in the frame $H^{-2}$, and a new metric corresponds to a new factorization. The algorithm may also multiply by the constraint map and its adjoint and solve with the normal matrix in any metric. Its task is weaker than computing a near point: it only has to predict the scale of the new centre $X_*$, that is, to output $C\succ0$ and $w$ with $C\preceq X_*\preceq wC$. Without any query the width $9n^2/2$ is free (\autoref{lem:free}), and a near point gives width $1.24$.

\begin{theorem*}[informal version of \autoref{thm:tradeoff}]
Let $Q\ge\sqrt n$. If $F^{1/2}Q^{3/2}=o(n)$ or $F^{3/2}Q^{5/4}=o(n)$, then every deterministic algorithm with $F$ metrics and $Q$ queries leaves width $10^{-12}n^2$ on some SDP halving.
\end{theorem*}

Width $\Omega(n^2)$ matches the free width up to a constant factor. So a constant number of metrics needs $Q=\Omega(n^{4/5})$ queries, $\sqrt n(\ln n)^{O(1)}$ queries need $\sqrt n/(\ln n)^{O(1)}$ metrics, and $Q=O(\sqrt n)$ queries need $\Omega(\sqrt n)$ metrics, which short steps attain (\autoref{cor:budgets}). The frame method of \cite{2701.long-steps-self-concordant-barriers} uses $F=O(\log\log n)$ and $Q=O(n\log\log n)$, inside the allowed region. The same bounds hold with products, adjoints and solves (\autoref{prop:solves}). For LPs, width $\sqrt n$ needs $\Omega(n^{2/3})$ products with the old projection (\autoref{thm:lp}), and the derivatives of the path at the old centre up to order $2^{\Omega(\sqrt n)}$ do not improve on the free width (\autoref{thm:deriv}).

\paragraph{What escapes.} The lower bounds locate the difficulty in the scale of the target, and \autoref{sec:escape} shows that the scale is all that is missing. If a prediction of width $w\le n^{1/2-\eta}$ is known, spectral clipping into its box $[C,wC]$ gives a halving with $\lceil 2/\eta\rceil$ frames of $\lceil\sqrt n\,\rceil$ iterations (\autoref{thm:box}). For the chain of \autoref{sec:frames} a prediction of width $12$ can be written down from the data. The hard instances of \autoref{sec:oracle} are learned by algorithms outside the black-box models: by an algorithm that reads the constraint matrix (\autoref{prop:smallkernel}), by reading the entries of factorizations (\autoref{thm:densefactors}), by the closure of the identity under the projection and the Jordan product (\autoref{prop:jordan}), or by random probes (\autoref{prop:random}). \autoref{sec:experiments} shows the mechanisms in computations at $n$ between $10^4$ and $1.6\cdot10^{11}$.

\subsection{Techniques}

\paragraph{A chain with weak links.} The LP of \autoref{thm:frames} is a chain of $s$ sites. A heavy source moves the centre of every site by a factor of order $sL$, and consecutive sites are coupled by links of weight $1/L$, with repeated companion rows that make the columns exactly orthogonal. In one frame of $T\le L/8$ iterations a signal crosses a link with the factor $2\sqrt2T/L<\frac12$, so after $O(\log n)$ sites even a polynomially large signal is negligible. The signal arriving at a site may be arbitrarily large, but the incoming link vector has entries of one sign, and the barrier map sends a vector along this link back into its own span up to an additive constant; this is what controls it. At small amplitudes the barrier map squares the signal, which yields a doubly exponential bound on the untouched suffix that survives the next change of frame.

\paragraph{Residual tests and spikes.} Every answer of the projection oracle is determined by a \emph{residual test}, a matrix that every direction added later must annihilate, so an adversary can answer before the instance is fixed. A matrix lemma (\autoref{lem:flat}) gives a unit vector on which all tests of a small subspace are flat, and hence a spike, a rank-one matrix up to a small correction, that annihilates all tests. In the trade-off each new metric starts a stage, a chain of link directions chosen online under the metric of the query being answered. Positive definiteness of the centre keeps consecutive stage variables within $O(1/F)$ of each other, so the scale set by a heavy source passes through all stages, and a terminal pair of spikes, chosen after the last query, receives it in one of two orders; the two centres differ by the factor $\Omega(n^2)$ on a fixed vector.

\subsection{Related work}

\paragraph{Fast SDP solvers.} Jiang, Kathuria, Lee, Padmanabhan and Song \cite{JKLPS20} and Huang, Jiang, Song, Tao and Zhang \cite{HJSTZ22} take about $\sqrt n$ short steps and make a step cheap by low-rank updates of the slack matrix, which make forming the normal matrix cheap; \cite{HJSTZ22} also maintain its inverse by lazy updates. Song and Zhang construct a barrier with parameter $\widetilde O(m)$ for $m\le n$ \cite{SZ26a}, and make an average step cheaper than reading the data by random sampling and the reuse of matrix products \cite{SZ26}. These works reduce the number or the cost of short steps; we ask how few factorizations a long step can use. The closest comparison is the work of Yamashita and Yang \cite{YY26}, who use one factorization per step of a long-step predictor-corrector method with $O(n\log(1/\varepsilon))$ steps.

\paragraph{Lower bounds for interior-point methods.} Todd and Ye \cite{TY96} bound from below the number of iterations of long-step primal-dual methods for LP, and Allamigeon, Benchimol, Gaubert and Joswig \cite{ABGJ18} and Allamigeon, Gaubert and Vandame \cite{AGV22} construct LPs whose central paths force exponentially many iterations, so that no interior-point method that follows a self-concordant barrier is strongly polynomial. These results count iterations, each with its own factorization, over the whole path; ours count the factorizations of a single halving when the iterations between them are cheap.

\paragraph{Query complexity with matrix access.} Nemirovsky and Yudin \cite{NY83} founded the oracle complexity of optimization. Sun, Woodruff, Yang and Zhang \cite{SWYZ21} study what matrix--vector products reveal about a matrix, and Braverman, Hazan, Simchowitz and Woodworth \cite{BHSW20} bound the number of such products for linear regression. Our projection model is a model of this kind in which a query is a projection in a chosen metric and a metric stands for a factorization. Park and Ryu \cite{PR22} show that Halpern's iteration is exactly optimal, in the worst case over nonexpansive maps, among methods whose iterates lie in the span of earlier evaluations, so a faster frame method must use the structure of the map, as the positive results of \autoref{sec:escape} do.

\subsection{Organization}

\autoref{sec:prelim} recalls the frame method and defines interval rules, the oracle models and scale prediction. \autoref{sec:frames} proves the lower bounds for the frame method and \autoref{sec:oracle} the black-box lower bounds. \autoref{sec:escape} treats the positive results, including explicit input and readable factorizations, \autoref{sec:experiments} the experiments, and \autoref{sec:discussion} the scope of the lower bounds, the constants and open problems.

\section{Preliminaries}\label{sec:prelim}

\subsection{Halvings in normal form}

Let $\varphi$ be a self-concordant barrier with parameter $\nu$ for the cone $K$ of \eqref{eq:cp}. The pairs of a primal point $x$ with $\cA x=b$ and a dual slack $c-\cA^*y$ form an affine space $\cL$, and $\ip{x-x'}{\cA^*(y'-y)}=0$ for any two pairs. The $\tau$-centre is the pair in $\cL$ whose slack is $-\tau\nabla\varphi(x)$. Its distance from a point $x$ in the interior of $K$ is the symmetric Bregman distance
\[
D(x)=\ip{\nabla\varphi(x)-\nabla\varphi(x_\tau)}{x-x_\tau}\ \ge0 ,
\]
and $x$ is a \emph{near point} if $D(x)\le\frac1{100}$. For the log barrier and the log-determinant barrier,
\begin{equation}\label{eq:D}
D(x)=\sum_{i=1}^n\Big(\frac{x_i}{x_{\tau,i}}+\frac{x_{\tau,i}}{x_i}-2\Big),\qquad
D(X)=\tr\big(X_\tau^{-1}X+X^{-1}X_\tau\big)-2n .
\end{equation}

A \emph{halving} goes from the $\tau$-centre to the $\frac\tau2$-centre. Let $x_\tau$ be the exact $\tau$-centre of an LP. The substitution $x=x_\tau\circ\tilde x$ (coordinatewise product) turns the objective into $\tau\ip{\one}{\tilde x}$ plus a constant on the feasible set, because $c\circ x_\tau=\tau\one+x_\tau\circ\cA^*y$ and $\ip{\cA^*y}{x}=\ip yb$. Multiplying the objective by $2/\tau$, the halving becomes the following problem in \emph{normal form}: for a subspace $\cU\subseteq\R^n$ (the \emph{direction space}) and a parameter $\theta\in[1,2]$, the centre at parameter $\theta$ minimizes
\begin{equation}\label{eq:normalLP}
2\ip{\one}x-\theta\sum_i\log x_i\qquad\text{over}\quad x\in\one+\cU,\ x>0 .
\end{equation}
The old centre is $\one$ at $\theta=2$, because the gradient $2\one-2/x$ vanishes there; the new centre $x_*$ is the minimizer at $\theta=1$. The dual affine space is $2\one+\cU^\perp$. For SDPs the normal form has a subspace $\cU$ of the space $\cS^n$ of symmetric matrices with the trace inner product, the objective $2\tr X-\theta\log\det X$ over $X\in I+\cU$, $X\succ0$, the old centre $I$ and the new centre $X_*$. An LP in normal form is the SDP in normal form whose direction space consists of diagonal matrices. All centres exist and are unique, because $2\tr X-\theta\log\det X$ is strictly convex on the positive definite cone and tends to infinity at its boundary and at infinity, and $I$ is feasible.

\subsection{The frame method}\label{sec:framemethod}

We recall the method of \cite{2701.long-steps-self-concordant-barriers} for the normal form; we need it for LPs in \autoref{sec:frames}, and the SDP form shows how a frame relates to the oracle of \autoref{sec:models}. Fix a \emph{frame}, a vector $d>0$ for LPs or a matrix $P\succ0$ for SDPs, and write $H=P^{-1/2}$; for LPs $H=\diag(d)^{-1/2}$. Fix the target $\theta\in[1,2]$ and $\kappa=2/\theta$. For a primal point $X\in I+\cU$ and a dual slack $\Sigma\in2I+\cU^\perp$, in the scaled variables $\xi=HXH$ and $\sigma=H^{-1}\Sigma H^{-1}/\theta$ the primal affine space is $H^2+H\cU H$ and the dual affine space is $\kappa H^{-2}+(H\cU H)^\perp$, since $\ip{H^{-1}\Sigma H^{-1}}{HGH}=\ip\Sigma G$. The centre is the pair with $\sigma=\xi^{-1}$. With Minty's variable $z=\xi-\sigma$ \cite{Minty62}, the equation $\xi-\xi^{-1}=z$ has the solution
\[
\xi(z)=\tfrac12\big(z+(z^2+4I)^{1/2}\big),\qquad \Phi(z)=\xi+\sigma=(z^2+4I)^{1/2} .
\]
Let $\cP_H$ be the orthogonal projection onto $H\cU H$. Given the sum $\Phi$ of a primal and a dual point, the primal point is $H^2+\cP_H(\Phi-H^2-\kappa H^{-2})$, and their difference is $N_\theta(z)$ with
\begin{equation}\label{eq:frameN}
N_\theta(z)=-\Phi(z)+2H^2+\cP_H\psi(z),\qquad \psi(z)=2\Phi(z)-2H^2-2\kappa H^{-2}.
\end{equation}
The linear part of $N_\theta$ is $(2\cP_H-I)\Phi$, a reflection applied to a nonexpansive map, so $N_\theta$ is nonexpansive; its unique fixed point $a$ is the variable of the target centre. For LPs all these objects are diagonal and we write them as vectors: $H^2=d^{-1}$, $\xi(z)=\frac12(z+\sqrt{z^2+4})$ and $\Phi(z)=\sqrt{z^2+4}$ act coordinatewise, and $\cP_H=\Pi^d$ is the orthogonal projection onto $\im(\diag(d)^{-1}G)$ if $\cU=\im G$. The point that belongs to $z$ is $P^{1/2}\xi(z)P^{1/2}$, or $d\circ\xi(z)$ for LPs; the frame itself belongs to $z=0$.

In each frame the method runs Halpern's iteration \cite{Halpern67} from $z_0=0$,
\begin{equation}\label{eq:halpern}
z_{t+1}=\tfrac{t+1}{t+2}\,N_\theta(z_t)\qquad(0\le t<T),
\end{equation}
and the point that belongs to $z_T$ is the next frame. One evaluation of $N_\theta$ is one \emph{iteration}: it needs one evaluation of $\Phi$, that is, one proximal map of the barrier in the frame (an eigenvalue decomposition for SDPs), and one projection $\cP_H$, that is, one linear system with the normal matrix of the frame, which is factorized once per frame.

\begin{lemma}[\cite{2701.long-steps-self-concordant-barriers}, with the residual bound of \cite{Lieder21}]\label{lem:halpern}
Let $D$ be the distance \eqref{eq:D} to the centre at parameter $\theta$. If $x$ belongs to $z$, then $D(x)=\frac14(\norm{z-a}^2-\norm{N_\theta(z)-a}^2)$. After $T$ steps of \eqref{eq:halpern} the point $x_T$ that belongs to $z_T$ satisfies $D(x_T)\le R^2/(4(T+1))$ with $R=\norm a$, and $R\le2(D_0+\sqrt{D_0})$ for the distance $D_0$ of the frame.
\end{lemma}

With $T+1=\lceil10\nu\rceil$ this gives $D_{j+1}\le(D_j^2+D_j)/(5\nu)$ for the distances of consecutive frames, hence $O(\log\log\nu)$ frames per halving \cite{2701.long-steps-self-concordant-barriers}. The bound $R^2/(4(T+1))\le(D_j+\sqrt{D_j})^2/(T+1)$ gives no decrease once $D_j\ge T+1$, and for $T=o(\nu)$ the distance $D_0$ of the first frame can be of order $\nu$. The lower bounds of \autoref{sec:frames} show that this is not a weakness of the analysis.

\subsection{Interval rules}\label{sec:intervalrules}

We bound a class of frame methods for LPs that contains the method above and its common modifications. Frames are numbered $k=0,1,\dots$ with $d^0=\one$, the exact old centre.

\begin{definition}[Inner steps and interval rules]\label{def:interval}
In frame $k$ with frame vector $d$, the \emph{states} are generated as follows. The first state is $z_0=0$. Each further state is a convex combination, with nonnegative scalar weights, of earlier states and of one \emph{fresh image} $N_\theta(z_{t'})$ of an earlier state, for any $\theta\in[1,2]$. At most $T$ fresh images are evaluated, so a frame has at most $T+1$ states. The physical points of the frame are $d\circ\xi(z_t)$ for all states $z_t$, including $z_0$, whose point is $d$. An \emph{interval rule} chooses the next frame $d'$, or the output, in each coordinate $i$ separately, as any number between the smallest and the largest value of $d_i\,\xi(z_{t,i})$ over the states of the frame. The \emph{factor cap} requires in addition $d_i/n\le d'_i\le nd_i$ for every $i$.
\end{definition}

Halpern's iteration \eqref{eq:halpern} is the special case with the weight $\frac{t+1}{t+2}$ on $N_\theta(z_t)$ and $\frac1{t+2}$ on $z_0=0$, and its last iterate, best iterate, damped iterate $d\circ\xi^{1/2}$ and clipped iterate $d\circ\clip_{[c^{-1},c]}\xi$ are interval rules. The clipping factor $c=\sqrt{2T}$ satisfies the factor cap for $1\le T\le n$ and $n\ge2$. Restarts of Halpern's iteration at an earlier state, changes of the target between evaluations and adaptive frame lengths are covered. The cost of an interval rule is the number of frames it starts before it outputs a near point, in exact arithmetic; an output chosen during frame $k$ counts as $k+1$ frames.

\subsection{Scale prediction and the oracle models}\label{sec:models}

\begin{definition}[Scale prediction]
A \emph{prediction} of width $w\ge1$ for the new centre $X_*$ of an SDP in normal form is a matrix $C\succ0$ with $C\preceq X_*\preceq wC$. For LPs it is a vector $C>0$ with $C\le x_*\le wC$ coordinatewise.
\end{definition}

\begin{lemma}[The free prediction]\label{lem:free}
$\tr(2X_*+X_*^{-1})=3n$. Hence $(3n)^{-1}I\preceq X_*\preceq\frac{3n}2I$, and $C=I/(3n)$ is a prediction of width $9n^2/2$. If $D(Y)\le\frac1{100}$ for some $Y\succ0$, then $Y/1.11\preceq X_*\preceq1.11\,Y$, a prediction of width $1.11^2<1.24$.
\end{lemma}

\begin{proof}
Stationarity gives $2I-X_*^{-1}\perp\cU$, and $X_*-I\in\cU$. Hence $0=\ip{X_*-I}{2I-X_*^{-1}}=2\tr X_*-n-2n+\tr X_*^{-1}$. Every eigenvalue $\lambda$ of $X_*$ satisfies $2\lambda\le3n$ and $1/\lambda\le3n$. For the second claim, every eigenvalue $\lambda$ of $Y^{-1/2}X_*Y^{-1/2}$ satisfies $\lambda+\lambda^{-1}-2\le D(Y)\le\frac1{100}$, so $|\log\lambda|\le0.1$ and $e^{0.1}<1.11$.
\end{proof}

So lower bounds on the width are lower bounds for computing near points, and the free prediction has width $\Theta(n^2)$; a lower bound of width $\Omega(n^2)$ is best possible up to a constant factor.

\begin{definition}[Projection model]\label{def:projmodel}
The direction space $\cU\subseteq\cS^n$ is hidden. A \emph{query} specifies a matrix $H\succ0$, the \emph{metric}, and a symmetric matrix $Y$, and returns $\cP_H(Y)$, the Frobenius projection of $Y$ onto $H\cU H=\{HGH:G\in\cU\}$. The algorithm knows $n$, $\dim\cU$, the old centre $I$ and the objective. It is deterministic, chooses each query from the previous answers, may interleave metrics, and performs arbitrary exact real computations between queries. Its costs are the number $F$ of distinct metrics and the number $Q$ of queries.
\end{definition}

An iteration of the frame method in the frame $P$ is one query with $H=P^{-1/2}$ by \eqref{eq:frameN}, so $F$ frames with $T$ iterations each form an algorithm with $F$ metrics and $Q=FT$ queries, and the method of \cite{2701.long-steps-self-concordant-barriers} has $F=O(\log\log n)$ and $Q=O(n\log\log n)$. A metric stands for a factorization; the model grants the factorization and hides its entries.

\begin{definition}[Linear-algebra model]\label{def:lamodel}
Let $\cA\colon\cS^n\to\R^m$ have orthonormal rows and kernel $\cU$, and give the algorithm $b=\cA I$. In addition to projections, the algorithm may call $X\mapsto\cA X$, $v\mapsto\cA^*v$ and $v\mapsto(\cA\cM_P\cA^*)^{-1}v$ with $\cM_P(X)=PXP$, for any $P\succ0$ and any right-hand sides. Each right-hand side is one call, and so is each projection query. Every metric $H=P^{-1/2}$ used in a solve or a projection counts, and the identity always counts, because $b=\cA I$ is supplied.
\end{definition}

The normal matrix $\cA\cM_P\cA^*$ is the matrix that the frame $P$ factorizes. Since $\cA X$ and $\cA^*v$ are available, products with $\cA\cM_{P'}\cA^*$ for any $P'$ cost no metric, so preconditioned Krylov methods and low-rank updates of factorizations are algorithms in this model, within the call budget. Factor entries are not revealed; \autoref{sec:factors} treats algorithms that read them.

\section{A lower bound for the frame method}\label{sec:frames}

\begin{theorem}[Frames of interval rules]\label{thm:frames}
For all sufficiently large $n$ and all integers $1\le T\le n$, let
\[
L=\big\lceil8\max\{T,n^{1/3}\}\big\rceil,\qquad s=\Big\lfloor\sqrt{n/(1024L)}\Big\rfloor ,
\]
and suppose $s\ge2$. There is an LP halving in the normal form \eqref{eq:normalLP}, with rational data and dimension $n$, on which every method of \autoref{def:interval} with at most $T$ fresh images per frame starts at least
\[
\min\Big\{\sqrt{s-1},\ \frac{s-1}{14\log_2n}\Big\}
\]
frames before it outputs a near point, and at least $(s-1)/(14\log_2n)$ frames under the factor cap.
\end{theorem}

For $T=\Theta(n^\alpha)$ with a fixed $\frac13\le\alpha<1$ we have $s=\Theta(n^{(1-\alpha)/2})$, so the bounds are $\Omega(n^{(1-\alpha)/4})$ frames and $\Omega(n^{(1-\alpha)/2}/\log n)$ frames under the cap: $\Omega(n^{1/8})$ and $\Omega(n^{1/4}/\log n)$ at $T=\Theta(\sqrt n)$, and $\Omega(n^{1/6})$ and $\Omega(n^{1/3}/\log n)$ at $T=\Theta(n^{1/3})$. The instance depends on $T$ only through $L$, and it works against all interval rules at once.

\paragraph{Idea.} The LP is a chain of $s$ sites. At the new centre every site has moved by a factor of order $sL$. A change of the frame reaches site $j$ only through the link from site $j-1$, whose weight is $1/L$; in $T\le L/8$ iterations a signal loses the factor $2\sqrt2T/L<\frac12$ per site. Within one frame the signal therefore dies out after $h=\lceil6\log_2n\rceil$ sites, and the sites beyond a front that advances by $O(\log n)$ per frame stay almost at their old values. The difficulty is that the frame also changes at the sites behind the front, by arbitrarily large factors, and that the front must be controlled uniformly over all interval rules.

\subsection{The chain}\label{sec:chain}

Let $S=sL$, $\rho=100s^2$ and $n_0=1000sS$. The direction space is $\cU=\im G$ with $G\in\R^{n\times s}$, and we write $x=\one+Gy$ for $y\in\R^s$. For $2\le j\le s$ let
\[
\mu_j=1+\frac{1-10s}{L}-\mathbf 1_{j<s}\,\frac{1+10s}{L}.
\]
The rows of $G$ are grouped into sites; a link belongs to its receiving site $j$.
\begin{center}\small
\begin{tabular}{@{}llrl@{}}
\toprule
site & row type & copies & coordinate of $x$\\
\midrule
$1$ & source & $n_0$ & $1-y_1/(4S)$\\
$1\le j\le s$ & main & $1$ & $1+y_j$\\
$2\le j\le s$ & single link & $1$ & $1+(y_j-y_{j-1})/L$\\
$2\le j\le s$ & repeated link & $\rho$ & $1-(y_{j-1}+y_j)/(10sL)$\\
$2\le j\le s$ & balance & $10S$ & $1-\mu_jy_j/(10S)$\\
\bottomrule
\end{tabular}
\end{center}
All other coordinates are fixed at $1$ (zero rows of $G$) and belong to site $1$. Since $L\ge8n^{1/3}$, we have $s\le n^{1/3}/90$ and $L\ge720s$; hence $0<\mu_j\le1$ and $\rho\le S$. The rows outside the source number $s+(s-1)(1+\rho+10S)\le12sS$, so there are at most $1012\,sS=1012\,s^2L\le n$ nonzero rows. The main rows form an identity submatrix, so $G$ has full column rank and the equations that define $\one+\cU$ have rational coefficients of polynomial length. The source, main and balance rows bound $y$, so the feasible set is bounded and all centres exist.

Let $g_j$ be the $j$-th column of $G$. It is supported on the sites $j$ and $j+1$. For $j\ge2$ its entries sum to $1+\frac{1-10s}L-\mathbf1_{j<s}\frac{1+10s}L-\mu_j=0$. Distinct columns are orthogonal: only consecutive columns overlap, on the links entering site $j$, with inner product $-L^{-2}+\rho/(10sL)^2=0$. The restriction $u_j$ of $g_{j-1}$ to the link rows of site $j$ has \emph{all entries negative} and norm $\norm{u_j}=\sqrt2/L$. This sign property is what controls an arbitrarily large incoming signal in \autoref{lem:prop}.

\begin{lemma}[The target is far]\label{lem:far}
At the new centre $y_1>3S/2$ and $y_j>S/2$ for every $j$.
\end{lemma}

\begin{proof}
At $\theta=1$ the centre minimizes $\sum_if(x_i)$, $f(x)=2x-2-\log x$, up to a constant. The function $f$ is convex with minimum $f(\frac12)=\log2-1>-1$, and $f\le0$ on $[\frac12,1]$. At the feasible point $y_j=2S$ for all $j$ the source entries are $\frac12$, the single links $1$, the repeated links $\frac35$ and the balances lie in $[\frac45,1]$; each main row costs $f(1+2S)\le4S$. So this point costs at most $n_0f(\frac12)+4sS$. If $y_1\le3S/2$, every source entry is at least $\frac58$, and the source costs at least
\[
n_0f(\tfrac12)+n_0\big(f(\tfrac58)-f(\tfrac12)\big)=n_0f(\tfrac12)+n_0\big(\tfrac14-\log\tfrac54\big)\ \ge\ n_0f(\tfrac12)+25sS,
\]
because $\log(1+t)\le t-t^2/2+t^3/3$ gives $\frac14-\log\frac54\ge\frac5{192}>\frac1{40}$. The at most $12sS$ other nonconstant rows cost more than $-12sS$, so the total exceeds $n_0f(\frac12)+13sS$, a contradiction. At the centre every single link is positive, so $y_j>y_{j-1}-L$, and $y_j>\frac32S-(s-1)L=\frac S2+L$.
\end{proof}

\subsection{One frame}\label{sec:oneframe}

Fix a frame $d>0$ and a target $\theta\in[1,2]$, $\kappa=2/\theta$. By \autoref{sec:framemethod}, with $\Pi^d$ the orthogonal projection onto $\im(\diag(d)^{-1}G)$,
\begin{equation}\label{eq:N}
N_\theta(z)=-\Phi(z)+2d^{-1}+\hat\psi,\qquad \hat\psi=\Pi^d\psi,\qquad \psi=2\Phi(z)-2d^{-1}-2\kappa d ,
\end{equation}
with $\Phi(z)=\sqrt{z^2+4}$ coordinatewise. Let $v(z)=\Phi(z)-2\one$. The scalar functions $\Phi$ and $v$ are $1$-Lipschitz, and $0\le v(t)\le\min\{|t|,t^2/4\}$.

\paragraph{A global size bound.} Let $\Lambda_k=\max_i\max\{d_i,1/d_i\}$ at the entry of frame $k$. Then $\norm{N_\theta(0)}\le(2+2\Lambda_k+4+2\Lambda_k+4\Lambda_k)\sqrt n\le16\Lambda_k\sqrt n$. The part of $N_\theta$ that depends on $z$ is $(2\Pi^d-I)\Phi(z)$, a reflection of a nonexpansive map, so $\norm{N_\theta(z)}\le\norm z+16\Lambda_k\sqrt n$. Norms do not increase under convex combinations with $0$ and earlier states, so after at most $T\le n$ fresh images every state satisfies
\begin{equation}\label{eq:size}
\norm{z_t}\le16T\Lambda_k\sqrt n\le16n^{3/2}\Lambda_k .
\end{equation}
Since $\xi(t)\le1+|t|$ and $\xi(t)^{-1}=\xi(-t)$, every interval rule gives $\Lambda_{k+1}\le\Lambda_k(1+16n^{3/2}\Lambda_k)\le n^3\Lambda_k^2$ for large $n$. With $\Lambda_0=1$ induction gives $\Lambda_k\le n^{3(2^k-1)}$, and under the factor cap $\Lambda_k\le n^k$. Let
\[
A_k=n^{10\cdot2^k},\qquad\text{or, under the factor cap,}\qquad A_k=n^{10(k+1)} .
\]
By \eqref{eq:size}, $\norm{\Phi(z_t)}\le\norm{z_t}+2\sqrt n$, hence $\norm{\hat\psi}\le\norm\psi\le42n^{3/2}\Lambda_k$ in frame $k$, and for large $n$, uniformly in $k$,
\begin{equation}\label{eq:Ak}
12+4\norm{\hat\psi}+2\norm\psi\le A_k .
\end{equation}

\paragraph{Cuts.} For $2\le i\le s$ let $\cC_i$ be the set of rows at the sites $i,\dots,s$. It contains the single link entering site $i$ and all $\rho$ repeated links that accompany it. For $j\le i-2$ the column $g_j$ vanishes on $\cC_i$, the restriction of $g_{i-1}$ to $\cC_i$ is $u_i$, and for $j\ge i$ the whole column lies in $\cC_i$. Let $\Pi_i$ be the orthogonal projection of $\R^{\cC_i}$ onto the span of $g_i,\dots,g_s$, and $\Gamma_i=2\Pi_i-I$. By the zero sums and the orthogonality of the columns, $\Pi_i\one=0$ and $\Pi_iu_i=0$. In the frame $k$ let
\[
E_i=\norm{(d-\one)_{\cC_i}},\qquad \varepsilon_{i,t}=\max_{t'\le t}\norm{z_{t',\cC_i}},\qquad \varepsilon_i=\max_t \varepsilon_{i,t},
\]
where the maxima run over all states of the frame, including $z_0=0$.

\begin{lemma}[A cut after arbitrary earlier scaling]\label{lem:cut}
Let $2\le i\le s$ and $E_i\le\frac12$ in frame $k$. For every state $z$ of the frame and every $\theta\in[1,2]$ there is a scalar $\zeta_z$ with
\[
N_\theta(z)_{\cC_i}=\Gamma_i\,v(z_{\cC_i})+\zeta_zu_i+e,\qquad \norm e\le A_kE_i .
\]
\end{lemma}

\begin{proof}
Since $\hat\psi=\Pi^d\psi$ lies in the image of $\diag(d)^{-1}G$, we have $d\circ \hat\psi=G\zeta$ for some $\zeta\in\R^s$. Restricted to $\cC_i$,
\[
(d\circ \hat\psi)_{\cC_i}=\zeta_{i-1}u_i+\sum_{j\ge i}\zeta_jg_j=\zeta_{i-1}u_i+\Pi_i\big((d\circ \hat\psi)_{\cC_i}\big).
\]
This identity is exact for every positive frame, because only $g_{i-1}$ crosses the cut and $\Pi_iu_i=0$. From now on all vectors are restricted to $\cC_i$. For $j\ge i$ the normal equation $\ip{g_j/d}{\hat\psi-\psi}=0$ of the projection involves only rows of $\cC_i$, so $\Pi_i[d^{-1}\circ(\hat\psi-\psi)]=0$ and
\[
d\circ \hat\psi=\zeta_{i-1}u_i+\Pi_i\psi+\Pi_i\big[(d-d^{-1})\circ \hat\psi+(d^{-1}-\one)\circ\psi\big].
\]
All frame entries on $\cC_i$ lie in $[\frac12,\frac32]$, so $|d_\iota^{-1}-1|\le2|d_\iota-1|$ and $|d_\iota-d_\iota^{-1}|\le3|d_\iota-1|$; the last bracket has norm at most $3E_i\norm{\hat\psi}+2E_i\norm\psi$. Next, $\psi=2v+4\cdot\one-2d^{-1}-2\kappa d$ and $\Pi_i\one=0$ give
\[
\Pi_i\psi-2\Pi_iv=-2\Pi_i(d^{-1}-\one)-2\kappa\Pi_i(d-\one),\qquad \norm{\Pi_i\psi-2\Pi_iv}\le4E_i+4E_i .
\]
Finally $N_\theta(z)=-v+2(d^{-1}-\one)+\hat\psi$ and $\hat\psi=d\circ \hat\psi+(\one-d)\circ \hat\psi$, with $\norm{2(d^{-1}-\one)}\le4E_i$ and $\norm{(\one-d)\circ \hat\psi}\le E_i\norm{\hat\psi}$. Collecting terms, $N_\theta(z)=-v+2\Pi_iv+\zeta_{i-1}u_i+e$ with
\[
\norm e\le\big(12+4\norm{\hat\psi}+2\norm\psi\big)E_i\le A_kE_i
\]
by \eqref{eq:Ak}. Here $\zeta_z=\zeta_{i-1}$, and no bound on it is needed; only the size bound sees the earlier frames.
\end{proof}

\subsection{Propagation within a frame}\label{sec:prop}

Fix a frame $k$ and write $A=A_k$. Let $h=\lceil6\log_2n\rceil$. Statements about cuts beyond site $s$ are void.

\begin{lemma}[Propagation]\label{lem:prop}
Let $2\le i_0\le s$ with $E_{i_0}\le A^{-4}$. Then $\varepsilon_{i_0+h}\le1/(16n)$ if $i_0+h\le s$, and for $i_0\le i<s$
\begin{equation}\label{eq:square}
\varepsilon_{i+1}\le \varepsilon_i^2/4+AE_i .
\end{equation}
\end{lemma}

\begin{proof}
\emph{A large incoming signal.} Work on $\cC_{i_0}$ and let $\cV_0=\operatorname{span}(u_{i_0})$. The coefficient $\zeta_z$ in \autoref{lem:cut} may be arbitrarily large, but $\Gamma_{i_0}$ preserves $\cV_0$ and $\cV_0^\perp$, since $\Pi_{i_0}u_{i_0}=0$. Moreover
\[
\dist(v(z),\cV_0)\le\dist(z,\cV_0)+2\sqrt{\rho+1}.
\]
Indeed, let $\zeta'u_{i_0}$ be the point of $\cV_0$ nearest to $z$. Since all entries of $u_{i_0}$ are negative, the coordinatewise absolute value $|\zeta'u_{i_0}|=-|\zeta'|u_{i_0}$ lies in $\cV_0$; and $v(\zeta'u_{i_0})$ differs from $|\zeta'u_{i_0}|$ by at most $2$ in each of the $\rho+1$ link entries and vanishes elsewhere. Now use that $v$ is $1$-Lipschitz. By \autoref{lem:cut} a fresh image satisfies $\dist(N_\theta(z)_{\cC_{i_0}},\cV_0)\le\dist(z_{\cC_{i_0}},\cV_0)+2\sqrt{\rho+1}+AE_{i_0}$. Distance to a subspace is a seminorm, so it does not increase under convex combinations with nonnegative weights of states whose distance is bounded. Hence all states satisfy $\dist(z_{t,\cC_{i_0}},\cV_0)\le T(2\sqrt{\rho+1}+A^{-3})$ and
\[
\hat\varepsilon_{i_0}:=\max_t\dist\big(v(z_{t,\cC_{i_0}}),\cV_0\big)\le(T+1)\big(2\sqrt{\rho+1}+1\big)\le n^3 .
\]

\emph{Weak links.} On $\cC_{i_0}$ the reflection is $\Gamma_{i_0}=-I+2\sum_{j\ge i_0}g_jg_j^\top/\norm{g_j}^2$. For $i>i_0$ its block from the rows of $\cC_{i_0}\setminus\cC_i$ to the rows of $\cC_i$ comes from the only column that crosses the cut, $g_{i-1}$. It maps the rows of site $i-1$ to $\cC_i$ and has norm at most $2\norm{u_i}/\norm{g_{i-1}}\le2\sqrt2/L$, because the main entry gives $\norm{g_{i-1}}\ge1$. The block from $\cC_i$ to itself has norm at most $1$. Restrict a fresh image to $\cC_i$. The term $\zeta_zu_{i_0}$ vanishes there. For $i=i_0+1$ we may subtract from $v$ its projection onto $\cV_0$ without changing $(\Gamma_{i_0}v)_{\cC_{i_0+1}}$, because $\Gamma_{i_0}\cV_0\subseteq\cV_0$ and $\cV_0$ vanishes on $\cC_{i_0+1}$; what remains on site $i_0$ has norm at most $\hat\varepsilon_{i_0}$. For $i>i_0+1$ the part of $v$ on site $i-1$ has norm at most $\norm{v(z_{\cC_{i-1}})}\le \varepsilon_{i-1}$. Let $\hat\varepsilon_i=\varepsilon_i$ for $i>i_0$. Using $\norm{v(z_{\cC_i})}\le\norm{z_{\cC_i}}$ and $E_{i_0}\le A^{-4}$, each fresh image of a state of the first $t$ steps, and hence each convex combination, satisfies
\[
\varepsilon_{i,t+1}\le \varepsilon_{i,t}+\tfrac{2\sqrt2}{L}\,\hat\varepsilon_{i-1}+A^{-3}.
\]
Summing over at most $T$ fresh images from $\varepsilon_{i,0}=0$ gives $\hat\varepsilon_i\le c_{\rm w}\hat\varepsilon_{i-1}+TA^{-3}$ with $c_{\rm w}=2\sqrt2T/L\le\sqrt2/4<\frac12$. Since $A\ge n^{10}$, $T\le n$ and $2^{-h}\le n^{-6}$,
\[
\varepsilon_{i_0+h}\le c_{\rm w}^h\hat\varepsilon_{i_0}+\frac{TA^{-3}}{1-c_{\rm w}}\le n^{-3}+2n^{-29}\le\frac1{16n}.
\]

\emph{Squaring.} Apply \autoref{lem:cut} at the cut $i$, which is allowed because $E_i\le E_{i_0}$. The term $\zeta_zu_i$ vanishes on $\cC_{i+1}$, and $\norm{v(z_{\cC_i})}\le(\sum_\iota z_\iota^4)^{1/2}/4\le\norm{z_{\cC_i}}^2/4$. So every fresh image restricted to $\cC_{i+1}$ has norm at most $\varepsilon_i^2/4+AE_i$. Every state is a convex combination of $0$ and fresh images, which gives \eqref{eq:square}.
\end{proof}

Weak coupling alone reduces a polynomial disturbance to $1/(16n)$. Squaring at small amplitudes produces the much smaller errors that the next frame needs, because the next frame rescales all earlier sites by arbitrary factors and multiplies the errors by $A_{k+1}$.

\subsection{Across frames}\label{sec:across}

\begin{proof}[Proof of \autoref{thm:frames}]
All logarithms are to the base $2$. At the entry of frame $k$ we maintain, for an integer $j_k\ge1$,
\begin{equation}\label{eq:inv}
E_i\le2^{-2^{\,i-j_k}}\qquad(j_k<i\le s).
\end{equation}
For $k=0$, $d^0=\one$ and $j_0=1$. Let $\Delta_k=\lceil\log(4\log A_k)\rceil$, $i_0=j_k+\Delta_k$ and $j_{k+1}=i_0+h$. If $j_{k+1}>s$ there is nothing to prove. Otherwise \eqref{eq:inv} gives $E_{i_0+l}\le2^{-2^{\Delta_k+l}}\le A_k^{-4\cdot2^l}$ for all $l\ge0$, so \autoref{lem:prop} applies with this $i_0\ge2$. Let $\pi_l=2^{-2^l}$, so that $\pi_{l+1}=\pi_l^2$. For $l\ge0$,
\[
A_kE_{j_{k+1}+l}\le A_k^{1-4\cdot2^l}\le(64n)^{-2^l}\le\frac{\pi_{l+1}}{16n},
\]
using $4\cdot2^l-1\ge3\cdot2^l$, $A_k^3\ge64n$ and $64^{-2^l}\le2^{-2\cdot2^l}/16$. We claim $\varepsilon_{j_{k+1}+l}\le \pi_l/(4n)$. For $l=0$ this is $\varepsilon_{j_{k+1}}\le1/(16n)$, and \eqref{eq:square} gives the induction step, since $\pi_l^2/(64n^2)+\pi_{l+1}/(16n)\le \pi_{l+1}/(4n)$.

Let $d'$ be the next frame and $E_i'$ its errors. The function $\xi$ is $1$-Lipschitz with $\xi(0)=1$. Each coordinate may take its value at a different state, and we pay for this freedom: for $i\ge j_{k+1}$ every row $\iota\in\cC_i$ has $d_\iota\le\frac32$ and
\[
|d'_\iota-d_\iota|\le d_\iota\max_t|\xi(z_{t,\iota})-1|\le2\max_t|z_{t,\iota}| .
\]
Bounding the square of a maximum over the states by the sum over the at most $T+1\le n^2$ states,
\[
E_i'\le E_i+2\Big(\sum_{\iota\in\cC_i}\max_tz_{t,\iota}^2\Big)^{1/2}\le E_i+2\sqrt{T+1}\,\varepsilon_i\le E_i+2n\varepsilon_i .
\]
With $E_{j_{k+1}+l}\le A_k^{-4\cdot2^l}\le \pi_l/2$ and $2n\varepsilon_{j_{k+1}+l}\le \pi_l/2$ this gives $E'_{j_{k+1}+l}\le \pi_l$, which is \eqref{eq:inv} for frame $k+1$. An output chosen during frame $k$ satisfies the same bound.

While $j_k<s$, \eqref{eq:inv} gives $E_s\le\frac14$, so the main coordinate of site $s$ is at most $\frac32$ in the point after $k$ frames. Its target value exceeds $1+S/2$ by \autoref{lem:far}, and its term in \eqref{eq:D} alone exceeds $\frac1{100}$. So a near point needs $j_k\ge s$.

Let $c_n=\lceil\log(40\log n)\rceil$. Without the cap, $\log A_k=10\cdot2^k\log n$, so $\Delta_k=k+c_n$ exactly and
\[
j_k=1+k(h+c_n)+\tfrac12k(k-1).
\]
If $k\le\sqrt{s-1}$ and $k(h+c_n)<\frac12(s-1)$, then $\frac12k(k-1)<\frac12(s-1)$ and $j_k<s$. Since $2(h+c_n)\le14\log n$ for large $n$, at least $\min\{\sqrt{s-1},(s-1)/(14\log n)\}$ frames are needed. Under the cap, $\Delta_k=\lceil\log(40(k+1)\log n)\rceil\le c_n+\lceil\log(k+1)\rceil$, so $j_k\le1+k(h+c_n+\lceil\log n\rceil)$ for $k\le n$. Since $h+c_n+\lceil\log n\rceil\le14\log n$, $j_k<s$ whenever $k<(s-1)/(14\log n)$, and this number is less than $n$.
\end{proof}

\paragraph{Semidefinite programs.} Let $\cU=\{\diag(Gy):y\in\R^s\}\subseteq\cS^n$. The SDP in normal form with this direction space has the old centre $I$. From a diagonal frame the projection $\cP_H$ maps diagonal matrices to diagonal matrices, $\Phi$ and $\xi$ act entrywise on them, and spectral clipping of $P^{-1/2}XP^{-1/2}$ acts entrywise. By induction all frames and states are diagonal and reproduce the LP, and $D$ in \eqref{eq:D} agrees. So \autoref{thm:frames} holds for the SDP version of the frame method with the update rules that act spectrally in the frame, in particular the last iterate and spectral clipping, the latter under the cap.

\subsection{Small iteration budgets: exact support}\label{sec:exactsupport}

\begin{proposition}[Exact support propagation]\label{prop:exact}
For every sufficiently large $n$ there is an LP halving in normal form, with rational data and dimension $n$, on which every method of \autoref{def:interval} evaluates at least $s=\lfloor\sqrt{n/1024}\rfloor$ fresh images in total before it outputs a near point. So $T$ iterations per frame need at least $s/T$ frames.
\end{proposition}

\begin{proof}
Use $s$ variables and the following rows; all other coordinates are fixed at $1$.
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
site & copies & coordinate of $x$\\
\midrule
$1$ & $1000s^2$ & $1-y_1/(4s)$\\
$2\le j\le s$ & one each & $1+y_j-y_{j-1}$ and $1+y_j+y_{j-1}$\\
$2\le j\le s$ & $10s$ & $1-2y_j/(10s)$\\
\bottomrule
\end{tabular}
\end{center}
There are at most $1012s^2\le n$ nonzero rows. The rows of the last type (and the source for $j=1$) are private to one column, so $G$ has full column rank, and the feasible set is bounded: the pairs bound $|y_{j-1}|$ once $y_j$ is bounded above. Each column $g_j$ with $j\ge2$ has zero sum, and consecutive columns are orthogonal because their overlap, the pair at site $j+1$, has entries $(-1,1)$ and $(1,1)$.

\emph{The target.} At the point $y_j=2s$ the source entries are $\frac12$, the pair entries $1$ and $1+4s$, with $f(1+4s)\le8s$, and the last rows $\frac35$, with $f<0$; so the rows outside the source cost at most $8s^2$. If $y_1\le3s/2$, the source costs more than $1000s^2\cdot\frac1{40}=25s^2$ above its minimum, while the at most $12s^2$ other nonconstant rows cost more than $-12s^2$. Hence $y_1>3s/2$ at the new centre. Positivity of the entries $1+y_j-y_{j-1}$ gives $y_j>y_{j-1}-1$, so $y_s>s/2$ and the last rows of site $s$ are below $0.9$ at the target.

\emph{Support.} Let $\Omega_l$ be the union of the supports of $g_1,\dots,g_l$, with $\Omega_0=\emptyset$. Suppose the frame differs from $\one$ only on $\Omega_l$ and the state $z$ is supported on $\Omega_{l+t}$, where $l+t<s$. Every column $g_j$ with $j\ge l+t+2$ is disjoint from $\Omega_{l+t}$, and the frame equals $1$ on its support, so the scaled column $g_j/d=g_j$ is orthogonal to all other scaled columns, whose overlaps with it carry the frame value $1$. On the support of $g_j$ the vector $\psi$ of \eqref{eq:N} is the constant $2-2\kappa$, so its projection onto $g_j$ is a multiple of $\ip{g_j}{\one}=0$. The other columns are supported on $\Omega_{l+t+1}$, and $-\Phi(z)+2d^{-1}$ vanishes outside $\Omega_{l+t}$. Hence every fresh image is supported on $\Omega_{l+t+1}$, and so is every convex combination. Starting from $z_0=0$, after $t$ fresh images in the frame the states are supported on $\Omega_{l+t}$, and every interval rule produces a frame that differs from $\one$ only on $\Omega_{l+t}$. By induction over the frames, until $s$ fresh images have been evaluated in total, the last rows of site $s$, which lie only in the support of $g_s$, keep the value $1$ in every frame and every output. One of them alone contributes more than $0.9+1/0.9-2>\frac1{100}$ to $D$.
\end{proof}

A signal travels one site per iteration in this family; the bound becomes weak at $T\approx\sqrt n$. The weak links and the common sign of the incoming link rows of \autoref{thm:frames} handle exactly that regime.

\section{Black-box lower bounds}\label{sec:oracle}

This section proves the metric--query trade-off for SDPs in the projection model (\autoref{thm:tradeoff}), extends it to products, adjoints and solves (\autoref{prop:solves}), and proves the bounds for LPs with the old projection (\autoref{thm:lp}) and for old-centre derivatives (\autoref{thm:deriv}). Two tools come first: a matrix lemma that hides a spike from linear tests, and residual tests, which let an adversary answer queries before the instance is fixed.

\subsection{Hiding a spike from linear tests}\label{sec:spike}

Let $\nuc\cdot$ be the nuclear norm and $\opn\cdot$ the operator norm on $\cS^{n'}$, paired by the trace inner product. For a subspace spanned by the orthonormal columns of a matrix $O$, the \emph{compression} of a symmetric matrix $M$ is $O^\top MO$, and a matrix on the subspace is extended by zero.

\begin{lemma}[Flat vector]\label{lem:flat}
Let $\mathcal S\subseteq\cS^{n'}$ be a linear subspace of dimension $r'<n'$. There is a unit vector $p$ with $|p^\top Yp|\le\nuc Y/(n'-r')$ for all $Y\in\mathcal S$, and a symmetric $Z$ with $\opn Z\le1/(n'-r')$ and $pp^\top+Z\perp\mathcal S$.
\end{lemma}

\begin{proof}
Let $\epsilon>0$ and let $Y_1,\dots,Y_K$ be a finite $\epsilon$-net, in the nuclear norm, of the nuclear unit ball of $\mathcal S$ that is symmetric, $-Y_j$ being in the net with $Y_j$. For $\beta>0$ let $p$ minimize $\operatorname{sm}_\beta(x)=\beta^{-1}\log\sum_j\exp(\beta\,x^\top Y_jx)$ on the unit sphere, and let $\pi_j\propto\exp(\beta\,p^\top Y_jp)$ and $\bar Y=\sum_j\pi_jY_j$. Let $u$ be a unit vector orthogonal to $p$ and to $Yp$ for all $Y\in\mathcal S$, and $x(\vartheta)=p\cos\vartheta+u\sin\vartheta$. The first derivatives $2u^\top Y_jp$ of $x(\vartheta)^\top Y_jx(\vartheta)$ vanish at $\vartheta=0$, so the variance term of the second derivative of $\operatorname{sm}_\beta\circ x$ vanishes and
\[
0\le(\operatorname{sm}_\beta\circ x)''(0)=2\big(u^\top\bar Yu-p^\top\bar Yp\big).
\]
Let $\mathcal O=(\operatorname{span}\{p\}+\mathcal Sp)^\perp$, of dimension at least $n'-r'-1$, and $\Pi_{\mathcal O}$ its orthogonal projection. Adding the Rayleigh quotient of $p$ to those of an orthonormal basis of $\mathcal O$,
\[
(\dim\mathcal O+1)\,p^\top\bar Yp\le\tr\big((pp^\top+\Pi_{\mathcal O})\bar Y\big)\le\nuc{\bar Y}\le1,
\]
so $p^\top\bar Yp\le1/(n'-r')$. Moreover $\max_jp^\top Y_jp\le\operatorname{sm}_\beta(p)=p^\top\bar Yp+\beta^{-1}\sum_j\pi_j\log(1/\pi_j)\le1/(n'-r')+\epsilon$ once $\beta\ge\epsilon^{-1}\log K$. The net is symmetric, so $|p^\top Y_jp|\le1/(n'-r')+\epsilon$ for all $j$, and $|p^\top Yp|\le1/(n'-r')+2\epsilon$ on the nuclear unit ball of $\mathcal S$. A limit point of these vectors $p$ as $\epsilon\to0$ satisfies the first claim, by homogeneity. The functional $Y\mapsto p^\top Yp$ on $\mathcal S$ has norm at most $1/(n'-r')$ with respect to the nuclear norm; by the Hahn--Banach theorem it extends to $\cS^{n'}$ with the same norm, and the duality of the nuclear and operator norms represents the extension as $Y\mapsto-\ip ZY$ with $\opn Z\le1/(n'-r')$.
\end{proof}

\begin{corollary}[Spikes]\label{cor:spike}
Let $r'=o(n')$ and let $\mathcal S$ be as in \autoref{lem:flat}. For large $n'$:
\begin{enumerate}
\item[(a)] there are a unit vector $\hat p$ and a symmetric $Z$ with $Z\hat p=0$ and $\opn Z\le4/n'$ such that the \emph{spike} $\Upsilon=\hat p\hat p^\top+Z$ is orthogonal to $\mathcal S$;
\item[(b)] for every $k'$ with $k'=o(n')$ there are orthonormal $p_1,\dots,p_{k'}$ and a symmetric $Z$ with $\opn Z\le2k'/n'$ such that $\sum_ip_ip_i^\top+Z\perp\mathcal S$.
\end{enumerate}
If $I\in\mathcal S$, the matrices orthogonal to $\mathcal S$ in (a) and (b) have trace $0$.
\end{corollary}

\begin{proof}
(a) Let $p,Z$ be as in \autoref{lem:flat} and $\epsilon_0=1/(n'-r')$. The quadratic form of $pp^\top+Z$ has magnitude at most $\epsilon_0$ on unit vectors orthogonal to $p$, and $pp^\top+Z\succeq-\epsilon_0I$. By the min--max principle all eigenvalues of $pp^\top+Z$ except the largest lie in $[-\epsilon_0,\epsilon_0]$, and the largest is at least $1-\epsilon_0$. Let $\Upsilon=(pp^\top+Z)/\lambda_{\max}(pp^\top+Z)$, let $\hat p$ be a top unit eigenvector, and replace $Z$ by $\Upsilon-\hat p\hat p^\top$. The other eigenvalues of $\Upsilon$ have magnitude at most $\epsilon_0/(1-\epsilon_0)=1/(n'-r'-1)\le4/n'$.
(b) Apply \autoref{lem:flat} $k'$ times, the $i$-th time in the orthogonal complement of $p_1,\dots,p_{i-1}$, to the tests of $\mathcal S$ compressed to this complement, and extend the corrections by zero. The $i$-th correction has norm at most $1/(n'-i+1-r')\le2/n'$, and the sum of the matrices $p_ip_i^\top+Z_i$ is orthogonal to $\mathcal S$.
\end{proof}

\subsection{Residual tests}\label{sec:residual}

In the projection model an adversary can answer a query before the direction space is fixed. For a query $(H,Y)$ with answer $\widehat Y$ we record the \emph{residual test} $M=H(Y-\widehat Y)H$.

\begin{lemma}[Residual tests]\label{lem:residual}
Let $\cU'\subseteq\cU''$ be subspaces of $\cS^n$, let $\widehat Y$ be the projection of $Y$ onto $H\cU'H$, and suppose every matrix of $\cU''$ is the sum of a matrix of $\cU'$ and a matrix $G$ with $\ip MG=0$, where $M=H(Y-\widehat Y)H$. Then $\widehat Y$ is also the projection of $Y$ onto $H\cU''H$.
\end{lemma}

\begin{proof}
$\widehat Y$ lies in $H\cU''H$, and $\ip{Y-\widehat Y}{HGH}=\ip MG=0$ for every such $G$, while $Y-\widehat Y\perp H\cU'H$.
\end{proof}

So an adversary may \emph{commit} columns of the direction space one at a time, answer each query by the projection onto the congruence by $H$ of the span of the committed columns, and add later only columns that annihilate all recorded tests: every answer then remains correct for the final instance, and a deterministic algorithm produces the same transcript on every completion of the committed columns by columns that annihilate all recorded tests. We write $\ip G{G'}_H=\tr(GH^2G'H^2)=\ip{HGH}{HG'H}$ and $\norm G_H=\Fro{HGH}$, and $[u,\ell]=u\ell^\top+\ell u^\top$ for vectors $u,\ell$. For a matrix $G$ supported on a subspace, in a basis of the subspace that diagonalizes the compression of $H^2$ with eigenvalues $\lambda_\alpha$,
\begin{equation}\label{eq:Hnorm}
\norm G_H^2=\sum_{\alpha,\beta}\lambda_\alpha\lambda_\beta G_{\alpha\beta}^2 .
\end{equation}

\subsection{The metric--query trade-off}\label{sec:tradeoff}

\begin{theorem}[Metrics against queries]\label{thm:tradeoff}
Let $F$ and $Q$ be positive integer functions of $n$ with $Q\ge\sqrt n$, and assume
\[
\text{(A)}\quad F^{1/2}Q^{3/2}=o(n)\qquad\text{or}\qquad\text{(B)}\quad F^{3/2}Q^{5/4}=o(n).
\]
For all sufficiently large $n$ and every deterministic algorithm in the projection model (\autoref{def:projmodel}) with at most $F$ metrics and at most $Q$ queries, there are two SDP halvings in normal form with identical transcripts for which every common prediction has width at least $10^{-12}n^2$. Both have $\dim\cU=2Fs+2$ with $s=\lceil Q/F\rceil+2$, and every direction is supported on a fixed set of at most $n/4$ coordinate axes, known to the algorithm.
\end{theorem}

By \autoref{lem:free}, $C=I/(3n)$ has width $4.5n^2$ without any query, so within the budgets of (A) and (B) no algorithm improves on the free prediction by more than the constant factor $4.5\cdot10^{12}$.

\begin{corollary}[Budgets]\label{cor:budgets}
A deterministic algorithm in the projection model that guarantees width $w\le\sqrt n$ on every SDP halving in normal form uses budgets with
\[
F=\Omega\Big(\max\Big\{\frac{n^2}{Q^3},\frac{n^{2/3}}{Q^{5/6}}\Big\}\Big)\qquad(Q\ge\sqrt n).
\]
In particular:
\begin{enumerate}
\item[(a)] with a constant number of metrics it uses $Q=\Omega(n^{4/5})$ queries;
\item[(b)] with $Q\le\sqrt n(\ln n)^{c_3}$ queries, for a fixed $c_3\ge0$, it uses $F=\Omega(\sqrt n/(\ln n)^{3c_3})$ metrics, so $O(\log\log n)$ metrics do not suffice;
\item[(c)] with $Q=O(\sqrt n)$ queries it uses $\Omega(\sqrt n)$ metrics, and $O(\sqrt n)$ metrics with one query each suffice;
\item[(d)] if $Q\le c_2F\sqrt n(\ln n)^{c_3}$ for fixed $c_2\ge1$ and $c_3\ge0$, then $F=\Omega(n^{3/22}/(\ln n)^{5c_3/11})$.
\end{enumerate}
\end{corollary}

\begin{proof}
If the ratio of $F$ to one of the two terms had a subsequence tending to $0$, then (A) or (B) would hold along it, and \autoref{thm:tradeoff} would give width $10^{-12}n^2>\sqrt n$. Parts (a), (b) and (d) are this bound evaluated at the stated budgets; for (d), replacing $Q$ by $c_2F\sqrt n(\ln n)^{c_3}$ makes $F^{3/2}Q^{5/4}$ of order $F^{11/4}n^{5/8}(\ln n)^{5c_3/4}$. For (c), a budget $Q<\sqrt n$ can be enlarged to $\lceil\sqrt n\,\rceil$, and at $Q=\Theta(\sqrt n)$ the first term is $\Theta(\sqrt n)$. For the upper bound, follow the path of the SDP from $\theta=2$ to $\theta=1$ with ratios $1+1/(32\sqrt n)$ and one Newton step per ratio, as in the proof of \autoref{prop:smallkernel}. The Newton step at the iterate $Y$ for the parameter $\theta$ is $Y^{1/2}\cP_H(I-\frac2\theta Y)Y^{1/2}$ with $H=Y^{-1/2}$, one query. Indeed, the scaled step is the projection of $I-Y^{1/2}X^{-1}Y^{1/2}$ onto $H\cU H$, where $X$ is the target centre, and stationarity $2I-\theta X^{-1}\perp\cU$ shows that the projections of $Y^{1/2}X^{-1}Y^{1/2}$ and of $\frac2\theta Y$ coincide. The model allows the exact square roots.
\end{proof}

\paragraph{Idea.} Each new metric starts a stage of the construction, and each stage is a chain of link directions chosen online against the queries, under the metric of the query being answered. Positive definiteness of the centre keeps consecutive stage variables within $O(1/F)$ of each other, so the scale set by a heavy source passes through all stages. After the last query, a terminal pair of spikes, chosen against all recorded tests, receives this scale in one of two orders; the two centres then differ by the factor $\Omega(n^2)$ on a fixed vector.

\paragraph{The construction.} Let $n_0=\lfloor n/16\rfloor$, $n_1=\lfloor n/(16F)\rfloor$ and $n_2=\lfloor n/32\rfloor$. The coordinate axes are split into a source of $n_0$ axes, $2F$ stages of $n_1$ axes and two terminal blocks of $n_2$ axes; this uses at most $n/4$ axes, and the others stay at the identity. In both regimes $F=o(Q)$ and $FQ=o(n)$, hence $Q=o(n_1)$ and $s=(1+o(1))Q/F$. Indeed $n\le Q^2$; in (A) this gives $F=o(Q)$, and multiplying $F^{1/2}Q^{3/2}$ by $(F/Q)^{1/2}$ gives $FQ=o(n)$; in (B) it gives $F=o(Q^{1/2})$ and even $F^2Q=F^{3/2}Q^{5/4}\cdot F^{1/2}Q^{-1/4}=o(n)$.

The direction space is described by $X-I$ as a linear function of free scalars: the stage variables $z_1,\dots,z_{2F+1}$, a terminal variable $y_\star$, and $s-1$ interior variables per stage. The source contributes $-z_1I_{n_0}/4$. In stage $i$, with a scale $c>0$ fixed separately in each construction below, $y_0=cz_i$, $y_s=cz_{i+1}$ and interior variables $y_1,\dots,y_{s-1}$, the stage contributes
\[
z_i\Xi_i+\sum_{j=1}^s\big((y_{j-1}+y_j)W_j+(y_j-y_{j-1})V_j\big),
\]
with traceless matrices $\Xi_i,W_j,V_j$ on the stage block. Each $V_j=[u_{\iota(j)},\ell_j]$ for an anchor vector $u_{\iota(j)}$ assigned to a metric $H_{\iota(j)}$ and a unit link vector $\ell_j$ orthogonal to all anchors. Let $J^\pm_j=W_j\pm V_j$, so $J^+_j$ multiplies $y_j$ and $J^-_j$ multiplies $y_{j-1}$.

After the last query, \autoref{cor:spike}(a), applied in each terminal block to the compressed tests and the identity, gives traceless spikes $\Upsilon_1,\Upsilon_2$ with top eigenvalue $1$ and all other eigenvalues of magnitude at most $4/n_2$. Let $\gamma_0=10^{-6}n$ and $y_\circ=y_\star/\gamma_0-4z_{2F+1}$. The two instances differ only in the terminal contribution,
\[
y_\star\Upsilon_1+y_\circ\Upsilon_2\qquad\text{or}\qquad y_\circ\Upsilon_1+y_\star\Upsilon_2 .
\]
We show that $y_\star>2\gamma_0$ and $1+y_\circ\le2/\gamma_0$ at both centres, so the two centres put very different eigenvalues on the top eigenvector of $\Upsilon_1$.

\paragraph{Stages.} A stage starts with the first query. Before a later query the adversary switches to a new stage if the query uses a new metric or if the present stage has answered $\lceil Q/F\rceil$ queries, counting a simultaneous switch once. There are at most $F-1$ switches of the first kind and at most $(Q-1)/\lceil Q/F\rceil<F$ of the second, so at most $2F$ stages. The active metrics of a stage are all metrics used up to and including its first query; they are constant during the stage. Each stage answers at most $s-2$ queries. On a switch the old stage is completed before the next one starts.

At the start of stage $i$ all earlier stages are completed, and $\Xi_i$ is chosen against all recorded tests. The column of $z_i$ is $K_i+cJ^-_1$ with $K_i=\Xi_i-I_{n_0}/4$ for $i=1$ and $K_i=\Xi_i+cJ^+_s$, with $J^+_s$ of the previous stage, for $i>1$. The interior columns are $J^+_j+J^-_{j+1}$, $1\le j<s$, and $cJ^+_s$ enters only the column of $z_{i+1}$.

\paragraph{Link requirements.} A pair $(W,V)$ is made under one active metric $H$, the metric of the query being answered if there is one. It satisfies:
\begin{enumerate}
\item $W$ and $V$ annihilate all recorded tests and, during an answer, $HYH$ of the query.
\item For pair $j+1$, made to answer query $j$ of the stage, $W$ and $V$ are $H$-orthogonal to the committed columns (those of earlier stages, the column of $z_i$ and the first $j-1$ interior columns) and to $J^+_j$.
\item $\norm W_H=\norm V_H$, so that $\ip{W+V}{W-V}_H=0$.
\end{enumerate}
Pair $1$ is chosen before the column of $z_i$ is committed and has no condition~2, and neither have the pairs made at a completion. Apart from condition~3 these are homogeneous linear conditions given by the matrices $M$, $HYH$ and $H^2GH^2$; there are at most $Q+1+(2Fs+2)+1<5Q$ of them for large $n$.

\paragraph{Invariant.} (a) The committed columns annihilate every recorded test, and every earlier answer is the projection of its query onto the span of the committed columns scaled by its metric. (b) The unattached half $J^+_j$ of the latest pair annihilates every recorded test.

At the start of the first stage there are no tests. At a later start, $J^+_s$ of the previous stage satisfies (b), and $\Xi_i$ and $J^-_1$ annihilate all tests by construction, so the column of $z_i$ can be committed, and the new $J^+_1$ satisfies (b). At query $j$ of a stage, $J^+_j$ is unattached. The adversary makes pair $j+1$, commits $J^+_j+J^-_{j+1}$, which annihilates all previous tests, and returns the projection $\widehat Y$ of $Y$ onto the congruence by $H$ of the committed span. Every committed column annihilates the new test $M=H(Y-\widehat Y)H$. The new $J^+_{j+1}$ annihilates $HYH$, and it is $H$-orthogonal to all committed columns: to the earlier ones and $J^+_j$ by condition~2, and to $J^-_{j+1}$ by condition~3. With $\widehat Y=HGH$ for $G$ in the committed span,
\[
\ip{J^+_{j+1}}M=\ip{J^+_{j+1}}{HYH}-\ip{J^+_{j+1}}G_H=0 .
\]
Condition~3 is used only for the metric of the present answer; later metrics may destroy it without changing any recorded test. At a switch or after the last query, pair $s$ has not been used in an answer, since at most $s-2$ queries were answered. The remaining pairs are made against all recorded tests, the remaining interior columns are committed, and $J^+_s$ remains available. If the algorithm stops early, the unused stages are made in the same way, with the current list of metrics or with the identity if the list is empty. Finally, at most $Q+1=o(n_2)$ compressed tests define $\Upsilon_1,\Upsilon_2$, so in both instances the columns of $z_{2F+1}$ (including $cJ^+_s$) and of $y_\star$ annihilate all tests. By \autoref{lem:residual} every answer is correct for both completions, and the deterministic algorithm produces the same transcript on both.

\subsection{Construction A: a common vector for all metrics}\label{sec:constrA}

Assume (A). Let $\Xi_i=0$ and $c=100F\sqrt s$. Then $sc/n_1=O(F^2s^{3/2}/n)=O(F^{1/2}Q^{3/2}/n)=o(1)$.

\paragraph{Links.} In a stage compress every active $H_\iota^2$ to the stage block. Let $\mathcal B_\iota$ be the span of the eigenvectors for its $\lfloor n_1/2\rfloor$ smallest eigenvalues, $\mathcal B_\iota^\perp$ the orthogonal complement in the stage, and $\lambda_\iota$ a number between the two parts of the spectrum. By \eqref{eq:Hnorm}, a matrix $G$ with range in $\mathcal B_\iota$ has $\norm G_{H_\iota}\le\lambda_\iota\Fro G$, and for range in $\mathcal B_\iota^\perp$ the reverse inequality holds.

There is a unit vector $u_0$ in the stage block with $\varkappa_\iota=\norm{\Pi_{\mathcal B_\iota}u_0}\ge\frac12$ for every active $\iota$. For $u_0$ uniform on the sphere and $n_{\rm b}=\lfloor n_1/2\rfloor$, the squared length $\norm{\Pi_{\mathcal B_\iota}u_0}^2$ has mean $n_{\rm b}/n_1$ and variance $2n_{\rm b}(n_1-n_{\rm b})/(n_1^2(n_1+2))$; rotational symmetry gives $\E[o_1^4]=3\E[o_1^2o_2^2]$ for the coordinates $o_i$ of $u_0$, and $\E[(\sum_io_i^2)^2]=1$ fixes both moments. By Chebyshev's inequality and a union bound the failure probability is $O(F/n_1)=o(1)$; fix a successful vector. Let $u_\iota=\Pi_{\mathcal B_\iota}u_0/\varkappa_\iota$.

To make pair $j$ under $H_\iota$, choose a unit $\ell_j\in\mathcal B_\iota$ orthogonal to $u_0$, to all $u_{\iota'}$, to the earlier $\ell_{j'}$ and to the earlier $p_{j'}$ defined below, such that $V_j=[u_\iota,\ell_j]$ satisfies conditions~1 and~2; these are $O(Q)=o(n_1)$ linear conditions on $\ell_j$. In $\mathcal B_\iota^\perp$ take the orthogonal complement of the projections of $u_0$, of all $u_{\iota'}$, of $\ell_1,\dots,\ell_j$ and of the earlier $p_{j'}$; it has dimension at least $n_1/2-O(Q)$. Apply \autoref{lem:flat} there to the compressed linear tests and the identity, and extend by zero, to obtain a traceless $p_jp_j^\top+Z_j$ with $\opn{Z_j}\le4/n_1$ that satisfies conditions~1 and~2. Its Frobenius norm is at least $1-4/n_1$, by testing on $p_j$. Let
\[
W_j=\alpha_j\big(p_jp_j^\top+Z_j\big),\qquad\alpha_j=\frac{\norm{V_j}_{H_\iota}}{\norm{p_jp_j^\top+Z_j}_{H_\iota}}\le\frac{\sqrt2\,\lambda_\iota}{(1-4/n_1)\lambda_\iota}\le3,
\]
because $\Fro{V_j}=\sqrt2$. This satisfies condition~3. Each $W_j$ annihilates $u_0$, and every $p_j$ is orthogonal to all $\ell_{j'}$, the later ones included, because the later $\ell_{j'}$ are chosen orthogonal to it.

\paragraph{Drift.} In a stage let $\partial y=(y_j-y_{j-1})_{1\le j\le s}$. Compress $X$ to the orthonormal list $u_0,\ell_1,\dots,\ell_s$:
\[
\begin{pmatrix}1&v^\top\\v&I+Z'\end{pmatrix},\qquad v_j=\varkappa_{\iota(j)}(y_j-y_{j-1}),\qquad\opn{Z'}\le\frac{24s}{n_1}\max_{0\le j\le s}|y_j| .
\]
Indeed $W_ju_0=0$, $u_0^\top V_{j'}u_0=0$ and $u_0^\top V_{j'}\ell_j=\varkappa_{\iota(j')}\mathbf 1_{j'=j}$, the terms $\ell_{j'}^\top V_j\ell_{j''}$ vanish because the links are orthogonal to all anchors, and of $W_j$ only $\alpha_jZ_j$ contributes to $Z'$, with both signs of the coefficients $y_{j-1}+y_j$ allowed. Positive definiteness gives $I+Z'-vv^\top\succ0$, so $\norm v^2<1+\opn{Z'}$. By the Cauchy--Schwarz inequality $\max_j|y_j|\le c|z_i|+\sqrt s\,\norm{\partial y}$, hence
\[
\tfrac14\norm{\partial y}^2\le1+\frac{24s}{n_1}\big(c|z_i|+\sqrt s\,\norm{\partial y}\big).
\]
For $|z_i|\le5$ the right side is $1+o(1)+o(1)\norm{\partial y}$ uniformly, so $\norm{\partial y}<3$ for large $n$, and
\[
|z_{i+1}-z_i|=|y_s-y_0|/c\le\sqrt s\,\norm{\partial y}/c<\frac3{100F}.
\]
So if $1<z_1<4$, induction over the at most $2F$ stages gives $|z_i|<5$ for all $i$ and $z_{2F+1}>\frac34$.

\paragraph{Trial cost.} At $z_i=2$ and $y_j=2c$ the stage is $I+4c\sum_jW_j\succeq I+Z''$ with $Z''=4c\sum_j\alpha_jZ_j$, $\opn{Z''}\le48cs/n_1=o(1)$. The perturbation is traceless, so the excess of $2\tr X-\log\det X$ over its value at $I$ is $-\log\det(I+4c\sum_jW_j)\le-\log\det(I+Z'')$. The negative eigenvalues of $Z''$ have total magnitude at most $n_1\opn{Z''}\le48cs$, and $-\log(1-x)\le2x$ for $0\le x\le\frac12$, so the excess is at most $96cs$. Over all stages this is $O(Fcs)=O(F^2s^{3/2})=o(n)$.

\paragraph{Rank.} If the total perturbation vanishes, the source gives $z_1=0$, the cross entries $v_j$ of stage $1$ give $y_j=y_0=0$ for all $j$ and then $z_2=0$, and so on through all stages; then the terminal contribution $y_\star(\Upsilon_1+\Upsilon_2/\gamma_0)$ forces $y_\star=0$. So the $2F(s-1)+(2F+1)+1=2Fs+2$ columns are independent.

\subsection{Construction B: a shared positive shift}\label{sec:constrB}

Assume (B), so that $F=o(\sqrt Q)$, $F^2Q=o(n)$ and $s/\sqrt Q\to\infty$. Let
\[
r_0=\lceil16\sqrt Q\,\rceil,\qquad\mathfrak a=512\sqrt F\,Q^{3/4},\qquad c=20F\sqrt Q .
\]
Then $\mathfrak ar_0/n_1=o(1)$ and $F\mathfrak ar_0=o(n)$, both of order $F^{3/2}Q^{5/4}/n$.

\paragraph{The shift.} In a stage let $\mathcal B_\iota$ be the span of the eigenvectors for the $\lfloor n_1/(4F)\rfloor$ smallest eigenvalues of the compression of $H_\iota^2$ to the stage block, and $\lambda_\iota$ the largest of these eigenvalues. Since $F^2Q=o(n)$, $\dim\mathcal B_\iota/Q\to\infty$. Let $\cW$ be the orthogonal complement of $\sum_\iota\mathcal B_\iota$ in the stage, so $\dim\cW\ge3n_1/4$ and $2r_0/\dim\cW\le4r_0/n_1$. Choose unit anchors $u_\iota\in\mathcal B_\iota$ one after another, each orthogonal to the earlier ones. By \autoref{cor:spike}(b) in $\cW$, with all recorded tests and the identity, compressed, as the tests,
\[
\Xi_i=\mathfrak a(\Pi+Z),\qquad\operatorname{rank}\Pi=r_0,\qquad\opn Z\le4r_0/n_1,\qquad\tr\Xi_i=0,
\]
where $\Pi$ is an orthogonal projection, both $\Pi$ and $Z$ act on $\cW$, and $\Xi_i$ annihilates all recorded tests; $Z$ need not commute with $\Pi$. Let $\mathcal R=\im\Pi$.

\paragraph{Links.} To make pair $j$ under $H_\iota$, choose a unit $\ell_j\in\mathcal B_\iota$ orthogonal to all anchors and to the earlier $\ell_{j'}$, such that $V_j=[u_\iota,\ell_j]$ satisfies conditions~1 and~2. Choose $W_j$ among the symmetric matrices supported on $\mathcal R$ as follows. Let $\Sigma_{<j}=\sum_{j'<j}W_{j'}$, and require $\ip{W_j}{\Sigma_{<j}}=0$ in the Frobenius inner product; then $\Fro{\Sigma_{<j}}^2=\sum_{j'<j}\Fro{W_{j'}}^2\le2(j-1)\le2s$ once we know $\Fro{W_{j'}}\le\sqrt2$. At least $r_0/2$ eigenvectors of $\Sigma_{<j}$ in $\mathcal R$ have eigenvalues of magnitude at most $2\sqrt{s/r_0}$, by the sum of squares. The symmetric matrices on their span have dimension at least $r_0^2/8\ge32Q$, and the fewer than $5Q$ linear conditions, zero trace and orthogonality to $\Sigma_{<j}$ leave a nonzero solution $\widetilde W$. The compression of $H_\iota^2$ to $\cW$ is at least $\lambda_\iota I$, since $\cW\perp\mathcal B_\iota$, and on $\mathcal B_\iota$ it is at most $\lambda_\iota I$. So, by \eqref{eq:Hnorm},
\[
W_j=\frac{\norm{V_j}_{H_\iota}}{\norm{\widetilde W}_{H_\iota}}\,\widetilde W
\]
satisfies condition~3 and $\Fro{W_j}\le\sqrt2\lambda_\iota/\lambda_\iota=\sqrt2$. Since $W_j$ acts on an invariant subspace of $\Sigma_{<j}$ on which $\Sigma_{<j}$ has norm at most $2\sqrt{s/r_0}$, we get $\opn{\Sigma_{<j}+W_j}\le\max\{\opn{\Sigma_{<j}},2\sqrt{s/r_0}+\sqrt2\}$, and by induction
\[
\Big\|\sum_{j=1}^sW_j\Big\|_{\mathrm{op}}\le2\sqrt{s/r_0}+\sqrt2 .
\]
No future metric or query is needed for this bound.

\paragraph{Drift.} On $\sum_\iota\mathcal B_\iota$ the anchors and links form an orthonormal list, and $\Xi_i$ and all $W_j$ vanish there. The principal block of $X$ for $u_\iota$ and the links made under $H_\iota$ has unit diagonal, zero entries between distinct links, and the cross entries $y_j-y_{j-1}$, $\iota(j)=\iota$. Positive definiteness gives $\sum_{\iota(j)=\iota}(y_j-y_{j-1})^2<1$, hence $\norm{\partial y}^2<F$ and
\[
|z_{i+1}-z_i|\le\sqrt{Fs}/c=\frac{1+o(1)}{20F}.
\]
As in construction A, $1<z_1<4$ implies $z_{2F+1}>\frac34$, and the same cross entries show that the $2Fs+2$ columns are independent.

\paragraph{Trial cost.} At $z_i=2$ and $y_j=2c$ the stage equals $I+2\mathfrak a\Pi+4c\sum_jW_j+2\mathfrak aZ$. All $W_j$ act on $\mathcal R$, and
\[
4c\big(2\sqrt{s/r_0}+\sqrt2\big)\le(40+o(1))\sqrt F\,Q^{3/4}<2\mathfrak a,
\]
using $s=(1+o(1))Q/F$ and $F=o(\sqrt Q)$; so $2\mathfrak a\Pi+4c\sum_jW_j\succeq0$. The perturbation is traceless, the negative eigenvalues of $2\mathfrak aZ$ have magnitude at most $8\mathfrak ar_0/n_1=o(1)$ and number at most $n_1$, and $-\log(1-x)\le2x$ for $0\le x\le\frac12$; so the excess cost of the stage is at most $2n_1\cdot8\mathfrak ar_0/n_1=16\mathfrak ar_0$, and over all stages $32F\mathfrak ar_0=o(n)$.

\subsection{Separation at the two centres}\label{sec:tradeoffsep}

\begin{proof}[Proof of \autoref{thm:tradeoff}]
Use construction A under (A) and construction B under (B); the rest of the proof applies to both. Let $f(x)=2x-2-\log x\ge0$. A block with a traceless perturbation contributes $\sum_if(\lambda_i)\ge0$ over its eigenvalues $\lambda_i$, up to the constant value at $I$.

\emph{The source.} At the trial point $z_i=2$, $y_j=2c$, $y_\star=8\gamma_0$, so $y_\circ=0$, the source is at the scalar minimizer $\frac12$ of $f$ and the stages cost $o(n)$. One terminal block is $I$, and the other has the top eigenvalue $1+8\gamma_0$ and all other eigenvalues at least $1-32\gamma_0/n_2>\frac12$; its cost is at most $64\gamma_0$, by the trace condition and $-\log(1+x)\le2|x|$ for $x\ge-\frac12$. So the centre costs at most $n_0f(\frac12)+64\gamma_0+o(n)$. If $z_1\le1$, every source entry is at least $\frac34$, and the source alone exceeds $n_0f(\frac12)$ by $n_0(\frac12-\log\frac32)>0.09n_0>64\gamma_0+o(n)$, a contradiction. Source positivity gives $z_1<4$, and the drift bounds give $z_{2F+1}>\frac34$ at the centre of either instance.

\emph{The terminal pair.} Write $\Upsilon_\star$ for the terminal spike that receives the coefficient $y_\star$ and $\Upsilon_\circ$ for the other one. Positivity of the centre on the top eigenvector of $\Upsilon_\circ$ gives $y_\circ>-1$, so $y_\star=\gamma_0(y_\circ+4z_{2F+1})>2\gamma_0$. For a spike $\Upsilon=\hat p\hat p^\top+Z$ with $Z\hat p=0$ and $\tr\Upsilon=0$ let $g_\Upsilon(x)=-\log\det(I+x\Upsilon)$. Adding $\tr\Upsilon=0$ to $g'_\Upsilon(x)=-\tr(\Upsilon(I+x\Upsilon)^{-1})$ gives, on its domain,
\[
g'_\Upsilon(x)=\frac x{1+x}+x\tr\big(Z^2(I+xZ)^{-1}\big).
\]
The variable $y_\star$ is free and appears only in the terminal blocks, whose perturbations are traceless, so stationarity in $y_\star$ reads $g'_{\Upsilon_\star}(y_\star)+g'_{\Upsilon_\circ}(y_\circ)/\gamma_0=0$. Here $g'_{\Upsilon_\star}(y_\star)\ge y_\star/(1+y_\star)>\frac12$, so $g'_{\Upsilon_\circ}(y_\circ)<0$ and $-1<y_\circ<0$. The trace term of $\Upsilon_\circ$ is at most $16/(n_2-4)$, and
\[
\frac1{1+y_\circ}=1+\gamma_0\,g'_{\Upsilon_\star}(y_\star)+y_\circ\tr\big(Z^2(I+y_\circ Z)^{-1}\big)\ge\gamma_0/2 .
\]
On the top eigenvector of $\Upsilon_1$ the first centre has the quadratic form $1+y_\star>2\gamma_0$, and the second centre has $1+y_\circ\le2/\gamma_0$, with its own values of the variables. A common prediction gives $X_*^{(1)}\preceq wC\preceq wX_*^{(2)}$, so $w\ge\gamma_0^2=10^{-12}n^2$.
\end{proof}

\subsection{Products, adjoints and solves}\label{sec:solves}

\begin{proposition}[The trade-off with products and solves]\label{prop:solves}
In the linear-algebra model (\autoref{def:lamodel}) the conclusion of \autoref{thm:tradeoff} holds for deterministic algorithms with at most $F$ metrics, the identity included, and at most $Q-1$ calls, under (A) or (B) for $F$ and $Q$.
\end{proposition}

\begin{proof}
Let $\bar n=n(n+1)/2$ and $m=\bar n-2Fs-2$; every completion has $\dim\cU=2Fs+2$, so all instances share the multiplier space $\R^m$. The adversary builds the isometry $\cA^*\colon\R^m\to\cU^\perp$ on demand, by matching an orthonormal list in $\R^m$ with an orthonormal list of matrices, each of which lies in $\cU^\perp$ for every completion. The at least $3n/4$ unused axes carry a fixed space of symmetric matrices of dimension $\Omega(n^2)$ that is orthogonal to $\cU$ in every completion.

For a call $\cA X$, one projection query with the identity metric gives the residual test $M_X=X-\cP_I(X)$, so $M_X\perp\cU$ in every completion, and $\cA X=\cA M_X$. If $M_X$ has a component orthogonal to the matrix list, its normalization is matched to a fresh multiplier direction; then $\cA M_X$ is read off the lists. The vector $b=\cA I$ is supplied in this way at the start. For a call $\cA^*v$, a component of $v$ orthogonal to the multiplier list is normalized and matched to a unit matrix of the fixed space that is orthogonal to the matrix list. For a solve with the metric $H=P^{-1/2}$ let $X_v=\cA^*v$ and $\cT(X)=HXH$, so that $\cT=\cM_P^{-1/2}$, and compute with one projection query
\[
M_v=\cT\big(\cT X_v-\cP_H(\cT X_v)\big),
\]
the residual test of the query $(H,\cT X_v)$. So $M_v\perp\cU$ in every completion, and $\cM_PM_v-X_v=-\cT^{-1}\cP_H(\cT X_v)\in\cU$. Let $y=\cA M_v$, read off the lists without a further query. Then $\cA^*y=M_v$ and $\cA\cM_P\cA^*y=\cA X_v=v$.

Each call uses at most one projection query, one more is used for $b$, and the lists have length at most twice the number of calls plus one, so fresh directions always exist and the queries fit the budget $Q$ of \autoref{thm:tradeoff}. At the end the lists are completed to isometries onto $\cU^\perp$ separately for the two instances. Both maps have orthonormal rows, the same $b$, and realize all answers, because no previously matched pair is ever changed.
\end{proof}

\subsection{Linear programs and the old projection}\label{sec:lporacle}

\begin{theorem}[Products with the old projection]\label{thm:lp}
Consider LP halvings in normal form whose direction space $\cU\subseteq\R^n$ is hidden, and deterministic algorithms that know $n$, $\dim\cU$, the old centre $\one$ and the objective, and access $\cU$ only through adaptive products $y\mapsto\Pi_\cU y$ with the orthogonal projection onto $\cU$. For all sufficiently large $n$, an algorithm that guarantees a prediction of width at most $\sqrt n$ on every such halving makes at least $c\,n^{2/3}$ products on some of them, for an absolute constant $c>0$.
\end{theorem}

\begin{proof}
\emph{Construction.} Let $s=(100l)^2$ for an integer $l$, $\Lambda =100\sqrt s$, $\varsigma=s^{1/16}$, $n_0=144s(\Lambda -1)^2/\Lambda $, an integer. In a \emph{high} block of $8s$ coordinates choose orthonormal vectors $e_j,\hat e_j$ ($1\le j\le s$) orthogonal to $\one$, and in a \emph{low} block of $8s$ coordinates orthonormal vectors $e'_j$ ($1\le j\le s$) orthogonal to $\one$. For a bit $\chi\in\{0,1\}$ and variables $y_0,y_1,\dots,y_s$ let
\begin{align*}
x^{\rm hi}&=\big(1+(\Lambda -1)y_0\big)\one+\Lambda \Big(\sum_{j=1}^sy_je_j+\sum_{j<s}(y_j+y_{j+1})\hat e_j+(1-\chi)y_s\hat e_s\Big),\\
x^{\rm lo}&=\big(1-(1-1/\Lambda )y_0\big)\one+\Lambda \Big(\sum_{j<s}(y_j-y_{j+1})e'_j+\chi y_se'_s\Big).
\end{align*}
Append $n_0$ \emph{source} entries $1-y_0/4$, $100s$ \emph{drive} entries $1-y_1/\varsigma$ and one \emph{detector} $x_{\rm d}=1-\varsigma y_1$. Then $n=116s+n_0+1=\Theta(s^{3/2})$, and $\dim\cU=s+1$ for both values of $\chi$. The columns are orthogonal: the column of $y_0$ is constant on each block and the other columns have mean zero on the high and low blocks, and consecutive columns of $y_j,y_{j+1}$ overlap in $\hat e_j$ with product $\Lambda ^2$ and in $e'_j$ with product $-\Lambda ^2$. The feasible sets are bounded and the centres exist.

\emph{Transcript.} On product number $j\le s-1$ the adversary chooses the triple $e_j,\hat e_j,e'_j$ after seeing the probe vector, orthogonal within its block to all probes so far, including the current one, to all earlier axes and to $\one$; the high block loses at most $j+2(j-1)+1$ dimensions and the low block at most $j+(j-1)+1$. It returns the projection onto the span of the columns of $y_0,\dots,y_j$, which are now determined. Every later column is orthogonal to this probe, because its axes, including the shared $\hat e_j$ and $e'_j$, were chosen against it. After the last product the remaining axes are chosen orthogonal to all probes. No answer depends on $\chi$, so with at most $s-1$ products the transcripts for $\chi=0$ and $\chi=1$ coincide.

\emph{Signs.} The sign of each axis is chosen when the axis is chosen, so that the vectors $\Sigma^{\rm hi}=\sum_je_j+2\sum_{j<s}\hat e_j+\hat e_s$ and $\Sigma^{\rm lo}=\sum_je'_j$ satisfy $\norm{\Sigma^{\rm hi}}_\infty,\norm{\Sigma^{\rm lo}}_\infty\le\ln(16s)+2$. In each block keep the partial sum $\Sigma'$ and the vector $\Sigma''$ of accumulated squared increments. For the next weighted axis $\pm v$, one sign does not increase $\sum_i(e^{\Sigma'_i}+e^{-\Sigma'_i})e^{-\Sigma''_i/2}$, because the average over the two signs multiplies each term by $\cosh(v_i)e^{-v_i^2/2}\le1$. The potential starts at $16s$, and $\Sigma''_i\le4$ because the weights are at most $2$ and the axes are orthonormal. So $e^{|\Sigma'_i|-2}\le16s$. The choice of signs does not interfere with the orthogonality conditions.

\emph{The reference point.} At $y_0=1$, $y_j=0$ the high, low and source entries equal $\Lambda $, $1/\Lambda $ and $\frac34$. With $f(x)=2x-2-\log x$ the derivative in $y_0$ of the high and low blocks is $8s(\Lambda -1)(2-\frac1\Lambda )+8s(1-\frac1\Lambda )(\Lambda -2)=24s(\Lambda -1)^2/\Lambda $, which the source cancels with $n_0\cdot(-\frac14)(2-\frac43)=-n_0/6$. The derivatives in $y_j$ on these three blocks vanish because $e_j,\hat e_j,e'_j\perp\one$. Let $u_i=x_i/x^{\rm ref}_i-1$ on the three reference blocks and $\phi(u)=u-\log(1+u)\ge0$. Since $f(x)-f(x^{\rm ref})=f'(x^{\rm ref})(x-x^{\rm ref})+\phi(u)$ and the linear terms cancel, the objective at parameter $1$ minus its value at the reference point is
\[
\mathcal H=\sum_{\rm ref}\phi(u_i)+100s\big(\phi(-y_1/\varsigma)-y_1/\varsigma\big)+\phi(-\varsigma y_1)-\varsigma y_1 .
\]
At the centre $\mathcal H\le0$, so $y_1\ge0$, and $y_1<1/\varsigma$ by positivity of the detector; hence $\sum_{\rm ref}\phi(u_i)\le100s/\varsigma^2+1=100s^{7/8}+1$.

\emph{Case $\chi=1$.} Since $\Sigma^{\rm lo}\perp\one$, telescoping gives $\ip{\Sigma^{\rm lo}}{u^{\rm lo}}=\Lambda ^2y_1$. For $|\epsilon|\le\frac12$, $\sup_{u>-1}(\epsilon u-\phi(u))=-\epsilon-\log(1-\epsilon)\le\epsilon^2$. With $\epsilon_i=\Sigma^{\rm lo}_i/\varsigma$, which is at most $\frac12$ in absolute value for large $s$, and $\norm{\Sigma^{\rm lo}}^2=s$,
\[
100s^{7/8}+1\ge\sum_{\rm lo}\phi(u_i)\ge \Lambda ^2y_1/\varsigma-s/\varsigma^2 .
\]
If $y_1\ge1/(2\varsigma)$, the right side is at least $(\Lambda ^2/2-s)/\varsigma^2=4999s^{7/8}$, a contradiction. So $x_{\rm d}>\frac12$.

\emph{Case $\chi=0$.} Let $\mathcal H'$ be $\mathcal H$ without the detector terms. At the centre $\mathcal H'_*\ge-100s\,y_1/\varsigma\ge-100s^{7/8}$. At the trial point $y_0=1$, $y_j=2/\varsigma$ for all $j\ge1$, which need not be feasible for the detector, the low and source deviations vanish and $u^{\rm hi}=2\Sigma^{\rm hi}/\varsigma$, which is small entrywise by the sign bound. With $\phi(u)\le u^2$ for $|u|\le\frac12$ and $\norm{\Sigma^{\rm hi}}^2\le5s$,
\[
\mathcal H'_{\rm trial}\le20s^{7/8}-200s^{7/8}+400s^{7/8}/\varsigma^2\le-170s^{7/8} .
\]
The detector is affine with value $-1$ at the trial point. Stationarity of the full problem gives $\nabla\mathcal H'_*=-f'(x_{\rm d}^*)\nabla x_{\rm d}$, and convexity of $\mathcal H'$ gives
\[
-70s^{7/8}\ge\mathcal H'_{\rm trial}-\mathcal H'_*\ge-f'(x_{\rm d}^*)\big(-1-x_{\rm d}^*\big)=\big(2-1/x_{\rm d}^*\big)\big(1+x_{\rm d}^*\big).
\]
As $0<x_{\rm d}^*\le1$, this forces $x_{\rm d}^*\le1/(35s^{7/8})$.

\emph{Conclusion.} The detector values of the two centres differ by a factor larger than $17.5s^{7/8}$, which exceeds $\sqrt n$ for large $s$ because $n=\Theta(s^{3/2})$. So an algorithm that guarantees width $\sqrt n$ makes at least $s=\Theta(n^{2/3})$ products. For other $n$, pad with coordinates fixed at $1$ up to the next size of the sequence; consecutive sizes have ratio tending to $1$.
\end{proof}

The adversary of \autoref{prop:solves} applies to this construction as well: with $2s$ additional coordinates fixed at $1$, which supply the vectors orthogonal to $\cU$, it answers $\lfloor s/2\rfloor$ calls to products with $\cA$ and $\cA^*$ and to solves with the old normal matrix with at most $s-1$ products with the old projection, and the orders of $n$ and of the bound are unchanged.

\subsection{Derivatives at the old centre}\label{sec:deriv}

\begin{theorem}[Old-centre derivatives]\label{thm:deriv}
For every sufficiently large $n$ let $s=\lfloor\sqrt{n/4096}\rfloor$. There are two LP halvings in normal form, with rational data, dimension $n$ and equal $\dim\cU$, whose central paths $x(\theta)$ and slacks $\theta/x(\theta)$ have the same derivatives of all orders below $2^{s-2}$ at $\theta=2$, while one coordinate of their new centres differs by a factor $\Omega(n^2)$. This is best possible up to a constant factor for predictions from these derivatives, the objective, the old centre and $\dim\cU$, by \autoref{lem:free}.
\end{theorem}

\begin{proof}
Use variables $y_1,\dots,y_s$, let $\mu_j=1$ for $2\le j<s$ and $\mu_s=4/s$, and the rows below; all other coordinates are fixed at $1$.
\begin{center}\small
\begin{tabular}{@{}rll@{}}
\toprule
copies & coordinate of $x$ & range\\
\midrule
$2000s^2$ & $1-y_1/(4s)$ & source\\
one each & $1+\mu_j(y_j-y_{j-1})$ and $1+\mu_j(y_j+y_{j-1})$ & $2\le j\le s$\\
$10s$ each & $1-2\mu_jy_j/(10s)$ & $2\le j\le s$\\
one & $x_{\rm t}=1+sy_s$ & terminal\\
$10s^2$ & $1-y_s/(10s)$ & terminal\\
\bottomrule
\end{tabular}
\end{center}
There are at most $4096s^2\le n$ nonzero rows. Consecutive columns are orthogonal by the cancellation in the shared pair. In column $j\ge2$ the incoming pair sums to $2\mu_j$, the balance group to $-2\mu_j$ and the outgoing pair to $0$; in column $s$ the terminal entries add $s-s=0$. So every column except the first has zero sum.

\emph{The target.} With $f(x)=2x-2-\log x$, the point $y_j=2s$ puts the source at its minimizer $\frac12$ and costs at most $12s^2$ elsewhere: each plus link costs at most $8s$, $x_{\rm t}$ at most $4s^2$, and all balance and terminal entries lie in $[\frac35,1]$ for $s\ge4$. If $y_1\le3s/2$, the source loses more than $2000s^2/40=50s^2$, while fewer than $23s^2$ other nonconstant rows gain less than $1$ each. So $y_1>3s/2$. For $2\le j<s$ positivity of the minus links gives $y_j>y_{j-1}-1$, so $y_{s-1}>s/2+2$, and $y_s>y_{s-1}-s/4>s/4$. Let $\ell_{\rm t}=1+\mu_s(y_s-y_{s-1})$ be the minus link of site $s$. Stationarity in the zero-sum column $s$ reads $g_s^\top(\one-1/x)=0$; the plus link, the balances and the terminal copies contribute nonnegative terms. Hence
\[
\mu_s(1/\ell_{\rm t}-1)\ge s(1-1/x_{\rm t})\ge s/2,\qquad x_{\rm t}>1+s^2/4,\qquad \ell_{\rm t}\le1/(1+s^2/8).
\]
The second LP exchanges the two rows $x_{\rm t}$ and $\ell_{\rm t}$. This keeps the old centre, the objective and $\dim\cU$, and the new centre of the second LP is the first one with the two coordinates exchanged; at the position of $x_{\rm t}$ the ratio is $x_{\rm t}/\ell_{\rm t}=\Omega(s^4)=\Omega(n^2)$.

\emph{Derivatives.} Let $u=2/\theta-1$, let $\Pi$ be the orthogonal projection onto $\cU$, and let $z=x-1/x$ in the frame $\one$. By \autoref{sec:framemethod} the centre at parameter $\theta$ is the solution of
\[
z=(2\Pi-I)\big(\sqrt{z^2+4}-2\one\big)-2u\,\Pi\one .
\]
At $(u,z)=(0,0)$ the derivative of the right side in $z$ vanishes, so the analytic implicit function theorem gives an analytic solution with $z=O(u)$. Group the rows by sites, the terminal rows belonging to site $s$. Each column is supported on its own site and the next, and the columns are orthogonal, so $2\Pi-I=-I+2\sum_jg_jg_j^\top/\norm{g_j}^2$ is block tridiagonal. Only $g_1$ has a nonzero sum, so $\Pi\one$ vanishes beyond site $2$. For the rows $z_{\ge j}$ at sites $\ge j$, $j\ge3$, the reflection maps input sites $\ge j-1$ to output sites $\ge j$ with norm at most $1$, and $\sqrt{4+\epsilon^2}-2\le\epsilon^2/4$ gives
\[
\norm{z_{\ge j}}\le\big\|\sqrt{z_{\ge j-1}^2+4}-2\one\big\|\le\norm{z_{\ge j-1}}^2/4 .
\]
Iterating from $\norm{z_{\ge2}}=O(u)$ gives $z_{\ge s}=O(u^{2^{s-2}})$. So both exchanged coordinates of $x$ equal $1+O(u^{2^{s-2}})$, their slacks $\theta/x$ equal $\theta+O(u^{2^{s-2}})$, and all other coordinates agree identically. Since $u$ is analytic in $\theta$ with a simple zero at $\theta=2$, all derivatives in $\theta$ of order below $2^{s-2}$ agree.
\end{proof}

In the projection model of \autoref{def:projmodel} the target parameter changes only the known offsets of \eqref{eq:frameN}, so \autoref{thm:tradeoff} already covers algorithms that combine the outputs of arbitrary schedules of targets within their budgets.

\section{What escapes the lower bounds}\label{sec:escape}

\subsection{A box that contains the target}

A cap on the size of an update does not tell the method which coordinates should move. A prediction of the scale of the target does, and it is all that the frame method needs. We call $[C,wC]=\{X:C\preceq X\preceq wC\}$ the \emph{box} of a prediction.

\begin{theorem}[Clipping into a box]\label{thm:box}
Consider an SDP halving in normal form with new centre $X_*$, and let $C\succ0$ and $w\ge1$ satisfy $C\preceq X_*\preceq wC$. Start with a frame $P_0$ with $C\preceq P_0\preceq wC$, for example $C$. In each frame run $T$ steps of \eqref{eq:halpern} at $\theta=1$ and replace the resulting point $X$ by
\[
\clip_{[C,wC]}(X)=C^{1/2}\clip_{[1,w]}\big(C^{-1/2}XC^{-1/2}\big)C^{1/2},
\]
where $\clip_{[1,w]}$ projects every eigenvalue onto $[1,w]$. Then the distances \eqref{eq:D} of the frames satisfy
\[
D_{k+1}\le\frac{w+2+w^{-1}}{4(T+1)}\,D_k,\qquad D_0\le nw .
\]
If $w\le n^{1/2-\eta}$ for a fixed $0<\eta\le\frac12$ and $T\ge\lceil\sqrt n\,\rceil$, then $\lceil2/\eta\rceil$ frames give a near point, for all sufficiently large $n$.
\end{theorem}

\begin{proof}
The distance $D$ is invariant under simultaneous congruence of $X$ and $X_*$, so we may take $C=I$. Diagonalize $X=\sum_i\lambda_iv_iv_i^\top$ with orthonormal $v_i$. Then
\[
D(X)+2n=\sum_i\Big(\lambda_i\,v_i^\top X_*^{-1}v_i+\frac{v_i^\top X_*v_i}{\lambda_i}\Big),\qquad v_i^\top X_*^{-1}v_i\in[w^{-1},1],\quad v_i^\top X_*v_i\in[1,w].
\]
Each term is a convex function of $\lambda_i$ with minimizer $(v_i^\top X_*v_i/v_i^\top X_*^{-1}v_i)^{1/2}\in[1,w]$, so clipping the eigenvalues to $[1,w]$ does not increase $D$; no simultaneous diagonalization of $X$ and $X_*$ is needed. If the frame $P$ lies in $[I,wI]$, the eigenvalues $\lambda'_i$ of $P^{-1/2}X_*P^{-1/2}$ lie in $[w^{-1},w]$. In the frame $P$ the start is $z_0=0$ and the fixed point is $a=\xi_*-\xi_*^{-1}$ with $\xi_*=P^{-1/2}X_*P^{-1/2}$, so
\[
R^2=\norm a^2=\sum_i(\lambda'_i-\lambda'^{-1}_i)^2=\sum_i(\lambda'_i+\lambda'^{-1}_i+2)(\lambda'_i+\lambda'^{-1}_i-2)\le(w+2+w^{-1})\,D(P).
\]
\autoref{lem:halpern} gives $D(X)\le R^2/(4(T+1))$, and clipping keeps this bound and returns a frame in $[I,wI]$. For $P_0\in[I,wI]$ each eigenvalue of $P_0^{-1/2}X_*P_0^{-1/2}$ lies in $[w^{-1},w]$, so $D_0\le n(w+w^{-1}-2)\le nw$. Finally $w+2+w^{-1}\le4w$, so the factor is at most $w/(T+1)\le n^{-\eta}$, and $D_k\le n^{3/2-k\eta}\le n^{-1/2}$ for $k=\lceil2/\eta\rceil$.
\end{proof}

So a method that computes a prediction of width $n^{1/2-\eta}$ with $O(1)$ factorizations and $\widetilde O(\sqrt n)$ cheap iterations would answer the question of \autoref{sec:intro} positively. \autoref{sec:oracle} shows that in the black-box models the prediction itself is as hard as the halving.

\subsection{An explicit box for the chain}

For the chain of \autoref{sec:chain} a prediction of constant width can be written down from the data before the first frame. Evaluate $y$ at the new centre and write $x_{\ell,j}=1+(y_j-y_{j-1})/L$ for the single link entering site $j$.

\begin{proposition}[A prediction for the chain]\label{prop:chainbox}
Let $C$ be the vector with the entries $S/2$ at the main rows, $1/(5L(s-j+1))$ at the single link entering site $j$, and $\frac12$ at all other rows. Then $C\le x_*\le12C$. Consequently the method of \autoref{thm:box} with $w=12$ and $T=\lceil\sqrt n\,\rceil$ reaches a near point on this family in three frames for large $n$, while every interval rule from the old centre needs the number of frames of \autoref{thm:frames}.
\end{proposition}

\begin{proof}
By \autoref{lem:far} all $y_j>S/2$. First, $y_j\le y_1$ for all $j$. Suppose a site $j\ge2$ maximizes $y_j$ over the chain. The column $g_j$ has zero sum, so stationarity at $\theta=1$ reads $g_j^\top(\one-1/x_*)=0$. Every term of this sum is nonnegative: the incoming single link is at least $1$ and has a positive coefficient, the outgoing single link, if present, is at most $1$ and has a negative coefficient, and the repeated links and balances are below $1$ and have negative coefficients. The main term is positive, a contradiction.

In the first column the actual derivative is $g_1^\top(2\one-1/x_*)=0$. Apart from the source its terms sum to more than $1-(1+10s)/L>0$: the main entry contributes more than $1$, the outgoing single link, which is at most $1$, at least $-1/L$, and the $\rho$ repeated links, which are below $1$, at least $-\rho/(10sL)=-10s/L$. So the source entries satisfy $2-1/x>0$, that is $x>\frac12$ and $y_1<2S$. Hence the balances lie in $[\frac45,1]$, the repeated links in $[\frac35,1]$, the source in $(\frac12,\frac58)$ and the main entries in $(S/2,2S+1]$.

For $j\ge2$ sum the equations $g_i^\top(\one-1/x_*)=0$ over $i=j,\dots,s$. The internal single links cancel, and with $\bar s_j=s-j+1$ sites,
\[
\frac{1/x_{\ell,j}-1}L=\sum_{i=j}^s\Big(1-\frac1{1+y_i}+\mu_i\big(\tfrac1{x_{{\rm b},i}}-1\big)\Big)+\frac{10s}L\Big[\big(\tfrac1{x_{{\rm r},j}}-1\big)+2\sum_{i=j+1}^s\big(\tfrac1{x_{{\rm r},i}}-1\big)\Big],
\]
where $x_{{\rm b},i}$ and $x_{{\rm r},i}$ are the balance and repeated link entries of site $i$. Each main term lies in $[\frac12,1]$, each balance term in $[0,\frac14]$, and the bracket term in $[0,\frac{20s}{L}\cdot\frac23\bar s_j]$. So the right side lies in $[\bar s_j/2,4\bar s_j]$, which gives $1/(5L\bar s_j)\le x_{\ell,j}\le2/(L\bar s_j)$. All other bounds were shown above. By \autoref{thm:box}, $D_k\le12n\,(12/\sqrt n)^k$, which is below $\frac1{100}$ for $k=3$ and large $n$.
\end{proof}

The box moves coordinates that have received no signal yet; this is exactly what the frame method cannot do from the old centre.

\subsection{A certificate from a primal-dual pair}

\begin{proposition}[Two-sided certificate]\label{prop:cert}
Let $(X_1,\Sigma_1)$ be a positive definite pair with $X_1\in I+\cU$ and $\Sigma_1\in2I+\cU^\perp$, the primal and dual affine spaces at $\theta=1$. Let
\[
G_1=X_1^{1/2}\Sigma_1X_1^{1/2},\quad C_0=X_1^{1/2}G_1^{-1/2}X_1^{1/2},\quad \tau_c=\frac{\tr\big((G_1^{1/2}-I)^2\big)}{\lambda_{\min}(G_1^{1/2})},
\]
and $w_0=\frac12(2+\tau_c+\sqrt{\tau_c(\tau_c+4)})\le2+\tau_c$. Then $C_0/w_0\preceq X_*\preceq w_0C_0$, a prediction of width $w_0^2$.
\end{proposition}

\begin{proof}
The pairs $(X_1,\Sigma_1)$ and $(X_*,X_*^{-1})$ lie in the same skew affine relation, so $\ip{X_1-X_*}{\Sigma_1-X_*^{-1}}=0$, that is, $\tr(\Sigma_1X_*+X_1X_*^{-1})=\tr(X_1\Sigma_1)+n$. Let $\widehat X=G_1^{1/4}X_1^{-1/2}X_*X_1^{-1/2}G_1^{1/4}$. By cyclicity $\tr(G_1^{1/2}\widehat X)=\tr(\Sigma_1X_*)$, $\tr(G_1^{1/2}\widehat X^{-1})=\tr(X_1X_*^{-1})$ and $\tr(G_1)=\tr(X_1\Sigma_1)$, hence
\[
\tr\big(G_1^{1/2}(\widehat X+\widehat X^{-1}-2I)\big)=\tr\big((G_1^{1/2}-I)^2\big).
\]
The matrix $\widehat X+\widehat X^{-1}-2I$ is positive semidefinite, and $\tr(G_1^{1/2}K)\ge\lambda_{\min}(G_1^{1/2})\tr K$ for $K\succeq0$. So $\tr(\widehat X+\widehat X^{-1}-2I)\le\tau_c$, and every eigenvalue $\lambda$ of $\widehat X$ satisfies $\lambda+\lambda^{-1}-2\le\tau_c$, that is $w_0^{-1}\le\lambda\le w_0$. Undoing the congruence gives the claim.
\end{proof}

One old projection gives a candidate pair. Let $\hat I=\cP_I(I)$, the projection of $I$ onto $\cU$, and $X_1=I-\hat I$, $\Sigma_1=I+\hat I$; then $X_1-I\in\cU$ and $\Sigma_1-2I=-(I-\hat I)\in\cU^\perp$. If $\opn{\hat I}\le c_1<1$, the pair is positive definite, $G_1=I-\hat I^2$, and $\tau_c\le\tr(\hat I^4)/\sqrt{1-c_1^2}$ because $1-\sqrt{1-r^2}\le r^2$. The certificate applies to every positive definite pair that a method finds, and the black-box lower bounds show that no method in those models finds a good pair within the stated budgets on every input.

\subsection{Learning an invariant algebra}

\begin{proposition}[Jordan closure]\label{prop:jordan}
Let $\cJ$ be the smallest linear subspace of $\cS^n$ that contains $I$ and is closed under $\cP_I$ and under the Jordan product $A\circ B=\frac12(AB+BA)$; for LPs the product is coordinatewise. If $\dim\cJ=O(\sqrt n)$, then $\dim\cJ$ old projections and no factorization of a normal matrix give a near point and a prediction of width $1.03$, with $O(n^{5/2})$ further operations for dense LPs and $O(n^{9/2})$ for dense SDPs.
\end{proposition}

\begin{proof}
Start an orthonormal list with $I/\sqrt n$; for each element apply $\cP_I$ once and form its Jordan products with the earlier elements and itself, and append the orthogonalized new directions. The span of the final list is $\cJ$, by closure and minimality. With $j_{\cJ}=\dim\cJ$ and the ambient dimension $n$ or $\bar n$, this costs $j_\cJ$ projections, $O(\bar nj_\cJ^3)$ operations for orthogonalization and $O(j_\cJ^2)$ products of cost $O(n)$ or $O(n^3)$.

Every positive definite $Y\in\cJ$ has $Y^{-1}\in\cJ$ by the Cayley--Hamilton theorem, since $\cJ$ contains all powers of $Y$. The restriction of $\cP_I$ to $\cJ$ is the projection onto $\cU_\cJ=\cJ\cap\cU$: it maps $\cJ$ into $\cJ\cap\cU$ and fixes $\cU_\cJ$. Let $Y$ minimize $2\tr Y-\theta\log\det Y$ on $I+\cU_\cJ$. Its gradient $2I-\theta Y^{-1}$ lies in $\cJ$ and is orthogonal to $\cU_\cJ$, so $\cP_I$ maps it to an element of $\cU_\cJ$ orthogonal to itself, that is, to $0$. So $Y$ is the centre of the full problem for every $\theta$. Now follow the path inside $I+\cU_\cJ$ as in the proof of \autoref{prop:smallkernel}, with a basis of $\cU_\cJ$ taken from the list; the centre movement is bounded by \cite[Lemma~2.2]{2701.long-steps-self-concordant-barriers}, $D\le\delta^2\nu/(1+\delta)\le\frac1{1024}$ for the ratio $1+\delta$, $\delta\le1/(32\sqrt n)$. A step costs $O(nj_\cJ^2+n)=O(n^2)$ operations for LPs and $O(n^2j_\cJ^2+n^3j_\cJ+n^3)=O(n^4)$ for SDPs, and there are $O(\sqrt n)$ steps.
\end{proof}

For the chains of \autoref{thm:frames} and \autoref{prop:exact}, the vectors that are constant on each row type of each site form a unital algebra under the coordinatewise product. It contains the columns of $G$ and is invariant under the projection onto their span, so it contains $\cJ$. Its dimension is $O(s)$, and $s=O(\sqrt n)$ in both families. So the old projection alone learns these families.

\subsection{Explicit input and readable factorizations}\label{sec:factors}

The hard instances of \autoref{thm:tradeoff} have $\dim\cU=2Fs+2=O(Q)=o(n)$ and known support, and the old normal matrix $\cA\cA^*=I_m$ of an orthonormal realization reveals nothing about them. They are easy for algorithms that see more than the black-box models allow. Let $\bar n=n(n+1)/2$, let $\cA\colon\cS^n\to\R^m$ have full row rank, $\cU=\ker\cA$ and $r=\dim\cU=\bar n-m$. We count exact real arithmetic, with $O(q'^\omega)$ operations for the multiplication, inversion and rank-revealing elimination of matrices of order $q'$, where $\omega=\frac94$ \cite{OpenAI26ub,OpenAI26eq}.

\begin{proposition}[Explicit input with a small kernel]\label{prop:smallkernel}
Given the entries of $\cA$ with $r\le n$, one elimination of order $m$, which costs $O(m^{9/4})$, and $O(n^{9/2})$ further operations compute a near point of the new centre and a prediction of width $1.03$.
\end{proposition}

\begin{proof}
Elimination gives a basis of $\cU$. If $r=0$, return $I$. Otherwise start at the exact old centre $I$ at $\theta=2$, decrease $\theta$ by successive ratios $1+\delta$ with $\delta=1/(32\sqrt n)$, the last one possibly smaller, down to $\theta=1$, and take one Newton step in $I+\cU$ at each new parameter; there are $O(\sqrt n)$ steps.

\emph{Movement of the centre.} Let $X_\theta$ and $X_{\theta'}$ be the exact centres at $\theta$ and $\theta'=\theta/(1+\delta)$, and $\lambda_i$ the eigenvalues of $X_{\theta'}^{-1/2}X_\theta X_{\theta'}^{-1/2}$. Testing the difference of the two stationarity conditions against $X_\theta-X_{\theta'}\in\cU$ gives
\[
D=\sum_i\big(\lambda_i+\lambda_i^{-1}-2\big)=\delta\sum_i\big(1-\lambda_i^{-1}\big).
\]
So $\sum_i\lambda_i^{-1}\le n$, and the Cauchy--Schwarz inequality with $1-\lambda^{-1}=\frac{\lambda-1}{\sqrt\lambda}\cdot\frac1{\sqrt\lambda}$ gives $D\le\delta\sqrt{nD}$, that is, $D\le\delta^2n=\frac1{1024}$. For $e_\lambda=\norm{\lambda-\one}_2$ we have $e_\lambda^2\le(1+e_\lambda)D$, hence $e_\lambda\le D+\sqrt D<0.033$.

\emph{One Newton step.} Suppose the previous iterate $Y$ satisfies $\Fro{X_\theta^{-1/2}(Y-X_\theta)X_\theta^{-1/2}}\le0.01$. Since $\opn{X_{\theta'}^{-1/2}X_\theta^{1/2}}^2\le1+e_\lambda$, its error about $X_{\theta'}$ is $e=\Fro{X_{\theta'}^{-1/2}(Y-X_{\theta'})X_{\theta'}^{-1/2}}\le e_\lambda+(1+e_\lambda)0.01<0.044$. Let $\widetilde X=Y^{-1/2}X_{\theta'}Y^{-1/2}$ and $\Pi$ the projection onto $Y^{-1/2}\cU Y^{-1/2}$. Subtracting the stationarity condition at $X_{\theta'}$ from the Newton equation at $Y$ shows that the scaled step to the new iterate $Y_+$ is $Y^{-1/2}(Y_+-Y)Y^{-1/2}=\Pi(I-\widetilde X^{-1})$; as $I-\widetilde X$ lies in the subspace, the scaled new error is $\Pi(2I-\widetilde X-\widetilde X^{-1})$. The eigenvalues of $\widetilde X^{-1}$ are $1+\epsilon_i$ with $\sum_i\epsilon_i^2=e^2$, and returning to the metric of $X_{\theta'}$ gives the new error at most $(1+e)\Fro{2I-\widetilde X-\widetilde X^{-1}}\le(1+e)e^2/(1-e)<0.01$. This keeps the iterates positive definite and closes the induction. At the end the symmetric distance is at most $0.01^2/0.99$, and $C=Y/1.01$ has width $1.01/0.99<1.03$.

\emph{Cost.} Let $\Bf$ be the map from coefficients to the basis of $\cU$. The restricted Hessian is, up to a scalar, the positive definite map $u\mapsto\Bf^*[Y^{-1}(\Bf u)Y^{-1}]$; after one inversion of $Y$, one product costs $O(n^2r+n^3)$. Exact conjugate gradients needs at most $r$ products, because the Krylov spaces of the right-hand side become invariant by dimension $r$ and then contain the solution, and exact conjugate gradients minimizes the quadratic over them; full orthogonalization of the directions adds $O(r^3)$. A step costs $O(n^2r^2+n^3r+r^3+n^3)=O(n^4)$, and the $O(\sqrt n)$ steps cost $O(n^{9/2})$.
\end{proof}

If dense factorizations of order $r$ are allowed, the $r$ Hessian images can be formed with $O(rn^{9/4})$ operations, multiplied by $\Bf^*$ with $O(\bar nr^{5/4})$ operations in square blocks, and solved with $O(r^{9/4})$ operations; for $1\le r\le n^{8/5}$ this is $O(n^4)$ per step, with $O(\sqrt n)$ factorizations of order $r$ in addition to the elimination.

\paragraph{Readable factorizations.} Suppose now that $\cA$ is hidden, but for any $P\succ0$ a factorization reveals the entries of the normal matrix $\cN(P)=\cA\cM_P\cA^*$; readable Cholesky factors give them with $O(m^{9/4})$ operations. A product with $\cA$ or $\cA^*$ fixes signs. Let $\Psi$ be an invertible $n\times n$ matrix, $\mathcal Q(X)=\Psi X\Psi^\top$, and $A'$ the matrix of $\cA\mathcal Q$ in the orthonormal basis $\mathbf e_i\mathbf e_i^\top$, $(\mathbf e_i\mathbf e_j^\top+\mathbf e_j\mathbf e_i^\top)/\sqrt2$ ($i<j$) of $\cS^n$. Partition $[n]$ into $g\ge3$ nonempty groups, and for each union $\mathcal I$ of two groups let $A'_{\mathcal I}$ consist of the $|\mathcal I|(|\mathcal I|+1)/2$ columns of $A'$ indexed by pairs in $\mathcal I$.

\begin{lemma}[Reconstruction from normal matrices]\label{lem:factorread}
Suppose every $A'_{\mathcal I}$ has full column rank, and for a known $v\in\R^m$ the vector $\alpha=(A')^\top v$ is known and has no zero entry. Then $6\binom g2$ factor reads and $O_g(m^{9/4}\log m)$ operations recover $\cA$ exactly, if $m=\Theta(\bar n)$.
\end{lemma}

\begin{proof}
Let $K_0=n^2+1$ and $\varpi_i=K_0+i$. The numbers $\lambda_{ij}=\varpi_i\varpi_j$, $i\le j$, are distinct: modulo $K_0$ they give $ij$, and then $(\lambda_{ij}-ij)/K_0-K_0=i+j$ gives the pair. Fix $\mathcal I$ and read the normal matrices at $P(\zeta)=\Psi\diag(\varpi_i(\zeta))\Psi^\top$, $\zeta=1,2,3$, with $\varpi_i(\zeta)=\varpi_i$ for $i\in \mathcal I$ and $\varpi_i(\zeta)=\zeta$ otherwise. Since $\cM_{P(\zeta)}=\mathcal Q\cM_{\diag(\varpi(\zeta))}\mathcal Q^*$, the reads are $A'\diag(\varpi_i(\zeta)\varpi_j(\zeta))(A')^\top$, quadratic polynomials in $\zeta$ whose constant term is $B_\lambda=A'_{\mathcal I}\Lambda_{\mathcal I}(A'_{\mathcal I})^\top$ with $\Lambda_{\mathcal I}=\diag(\lambda_{ij})_{i\le j\in \mathcal I}$. Interpolation gives $B_\lambda$, and a second triple of reads with all $\varpi_i$ replaced by $1$ gives $B_1=A'_{\mathcal I}(A'_{\mathcal I})^\top$. Let $R_{\rm sel}$ select $|\mathcal I|(|\mathcal I|+1)/2$ independent rows of $B_1$; then $R_{\rm sel}A'_{\mathcal I}$ is invertible, and
\[
\cK_{\mathcal I}=B_\lambda R_{\rm sel}^\top(R_{\rm sel}B_1R_{\rm sel}^\top)^{-1}R_{\rm sel},\qquad \mathbf g_{\mathcal I}=B_1v
\]
satisfy $\cK_{\mathcal I}A'_{\mathcal I}=A'_{\mathcal I}\Lambda_{\mathcal I}$ and $\mathbf g_{\mathcal I}=A'_{\mathcal I}\alpha_{\mathcal I}$. So $[\mathbf g_{\mathcal I},\cK_{\mathcal I}\mathbf g_{\mathcal I},\dots,\cK_{\mathcal I}^{\bar n_{\mathcal I}-1}\mathbf g_{\mathcal I}]=A'_{\mathcal I}\diag(\alpha_{\mathcal I})\,(\lambda_a^{j-1})_{a,j}$ with $\bar n_{\mathcal I}=|\mathcal I|(|\mathcal I|+1)/2$, and the Vandermonde matrix $(\lambda_a^{j-1})_{a,j}$ is invertible. This recovers every column of $A'_{\mathcal I}$. Every pair lies in some union $\mathcal I$, and $\cA=(\cA\mathcal Q)\mathcal Q^{-1}$. Writing $\mathbf K_l$ for the array of the first $l$ Krylov vectors, doubling it by adjoining $\cK_{\mathcal I}^l\mathbf K_l$ to $\mathbf K_l$ and squaring $\cK_{\mathcal I}^l$ costs $O(m^{9/4}\log m)$, and so does the final change of basis.
\end{proof}

\begin{proposition}[Known support]\label{prop:knownpad}
If $\cA\cA^*=I_m$ and all matrices of $\cU$ have their range in a known subspace of dimension at most $n/4$, then for large $n$ eighteen factor reads, one product with $\cA$ and $O(m^{9/4}\log m)$ operations recover $\cA$ deterministically.
\end{proposition}

\begin{proof}
Use orthonormal coordinates in which the $n_{\rm f}\ge3n/4$ axes orthogonal to the known subspace come first, let $\Psi_{ij}=j^{i-1}$, and split $[n]$ into three groups of almost equal size. For a union $\mathcal I$ of two groups, $|\mathcal I|\le2\lceil n/3\rceil\le n_{\rm f}$, and the first $n_{\rm f}$ rows of the columns of $\Psi$ in $\mathcal I$ have full column rank by the Vandermonde determinant. So their span $\cL_{\mathcal I}$ meets the known subspace only at $0$, and $\cU$ contains no nonzero matrix with range in $\cL_{\mathcal I}$. As $\mathcal Q$ maps the symmetric matrices on $\mathcal I$ onto those with range in $\cL_{\mathcal I}$, every $A'_{\mathcal I}$ has full column rank. Let $v=\cA(\mathbf e_1\mathbf e_1^\top)$; since $\mathbf e_1\mathbf e_1^\top\perp\cU$ and the rows are orthonormal, $\cA^*v=\mathbf e_1\mathbf e_1^\top$, so $\alpha$ is the coordinate vector of $\Psi^\top\mathbf e_1\mathbf e_1^\top\Psi=\one\one^\top$, with no zero entry. The support bound gives $m=\Theta(\bar n)$, and \autoref{lem:factorread} with $g=3$ applies.
\end{proof}

\begin{lemma}[A subspace that avoids the kernel]\label{lem:avoidkernel}
Let $j_r$ be the integer with $\binom{j_r+1}2\le r<\binom{j_r+2}2$. There is a subspace $\cL\subseteq\R^n$ of dimension $n-j_r$ such that no nonzero matrix of $\cU$ has its range in $\cL$.
\end{lemma}

\begin{proof}
We show that at most $j_r$ vectors $v_i$ suffice for $\{X\in\cU:Xv_i=0\ \forall i\}=\{0\}$; then $\cL=(\operatorname{span}\{v_i\})^\perp$ works. This is clear for $r=0$. Otherwise choose $v$ maximizing $\tau_v=\dim\cU v$ with $v^\top Yv\ne0$ for some $Y\in\cU$; both conditions hold on dense open sets. Let $Y_1v,\dots,Y_{\tau_v}v$ be a basis of $\cU v$. If $X\in\cU$ and $Xv=0$, then for every $v'$ and small $\epsilon\ne0$ the vector $Xv'=X(v+\epsilon v')/\epsilon$ lies in $\cU(v+\epsilon v')$, which is spanned by the still independent $Y_i(v+\epsilon v')$ by maximality of $\tau_v$; in the limit $Xv'\in\cU v$. By symmetry $Xv'\perp v$. So the kernel of $X\mapsto Xv$ on $\cU$ consists of matrices with range in $\cU v\cap v^\perp$, of dimension $\tau_v-1$; hence $r-\tau_v\le\binom{\tau_v}2$ and $r\le\binom{\tau_v+1}2$. If $r=\binom{j_r+1}2$ then $\tau_v\ge j_r$, and otherwise $\tau_v\ge j_r+1$; in both cases $r-\tau_v<\binom{j_r+1}2$, so the kernel has a smaller value of $j_r$. Induction on this kernel proves the claim.
\end{proof}

\begin{theorem}[Readable factorizations on dense inputs]\label{thm:densefactors}
Fix $0<c_1<1$. For every full-row-rank $\cA$ with $r\le c_1\bar n$ and all sufficiently large $n$, a Las Vegas algorithm recovers $\cA$ with one product with $\cA^*$, an expected $O_{c_1}(1)$ factor reads and an expected $O_{c_1}(m^{9/4}\log m)$ further operations.
\end{theorem}

\begin{proof}
By \autoref{lem:avoidkernel}, $j_r\le\sqrt{2r}\le\sqrt{c_1n(n+1)}$. Fix an integer $g>2/(1-\sqrt{c_1})$ and partition $[n]$ into $g$ groups of almost equal size, so every union $\mathcal I$ has $|\mathcal I|\le2\lceil n/g\rceil\le n-j_r$ for large $n$. Let $X_v=\cA^*\mathbf e_1\ne0$. Regard the entries of $\Psi$ as indeterminates. For each $\mathcal I$ some maximal minor of $A'_{\mathcal I}$ is a nonzero polynomial: take $|\mathcal I|$ independent vectors in the subspace $\cL$ of \autoref{lem:avoidkernel} as the columns of $\Psi$ in $\mathcal I$ and complete to an invertible matrix. The entries of $\alpha$ are the coordinates of $\Psi^\top X_v\Psi$, nonzero polynomials because $x^\top X_vx\ne0$ for some $x$, which may be put in the one or two relevant columns. The product of these polynomials, of $\det\Psi$ and of one minor per $\mathcal I$ is a nonzero polynomial of degree at most $\deg_{\max}=n+2\bar n+2\sum_{\mathcal I}|\mathcal I|(|\mathcal I|+1)/2$. Drawing the entries of $\Psi$ independently and uniformly from $\{1,\dots,4\deg_{\max}\}$, it vanishes with probability at most $\frac14$ by the Schwartz--Zippel bound. Invertibility, the signs and the ranks of the interpolated $B_1$ are tested, and $\Psi$ is drawn again after a failure. Each attempt succeeds with probability at least $\frac34$, and \autoref{lem:factorread} gives the cost.
\end{proof}

On inputs with $r\le n$, reconstruction followed by \autoref{prop:smallkernel} gives a near point with $O(m^{9/4}\log m+n^{9/2})$ further operations, deterministically under \autoref{prop:knownpad} and in expectation under \autoref{thm:densefactors}. In particular the hard instances of \autoref{thm:tradeoff} are solved within these budgets.
\subsection{Random probes}

\begin{proposition}[Random probes learn a subspace]\label{prop:random}
For every subspace $\cU\subseteq\cS^n$ of known dimension $r\ge1$, an algorithm in the projection model with random choices, the single metric $I$ and an expected number of at most $2r$ queries computes a basis of $\cU$, and hence the new centre exactly.
\end{proposition}

\begin{proof}
Draw $Y_1,\dots,Y_r$ with independent coordinates, uniform on $\{1,\dots,2r\}$, in an orthonormal basis of $\cS^n$, and query $\cP_I(Y_j)$. For an orthonormal basis $O_1,\dots,O_r$ of $\cU$ the answers are $\sum_i\ip{O_i}{Y_j}O_i$, and they span $\cU$ if and only if $\det(\ip{O_i}{Y_j})_{ij}\ne0$. This determinant is a polynomial of degree $r$ in the coordinates, and it is not identically zero, as $Y_j=O_j$ shows. By the Schwartz--Zippel bound it vanishes with probability at most $\frac12$. The rank of the answers is checked, and the draw is repeated on failure.
\end{proof}

The hard instances have $\dim\cU=2Fs+2$, about $2Q$, in \autoref{thm:tradeoff} and $\dim\cU=s+1$ in \autoref{thm:lp}, so random probes solve both families with a constant factor more queries than the deterministic bounds allow.

\section{Experiments}\label{sec:experiments}

Except for the runs on random LPs below, all computations concern LP halvings in normal form with $\nu=n$ and count the frames of Halpern's iteration with $T$ iterations per frame until $D\le\frac1{100}$. Most instances consist of groups of equal coordinates with integer multiplicities, so that each instance is an honest LP of dimension $n$ and the reduction to the groups is exact.

\paragraph{Adversarial search against the original update.} A search over instances with $10$ to $40$ groups, warm-started from earlier hard instances, found the halvings of \autoref{tab:adv}. Every count was reproduced with an independent implementation and confirmed in $40$-digit and in $60$- to $100$-digit arithmetic. The $13$-frame instance at $n=10^7$, $T=3163$ keeps $13$ frames in $40$ of $40$ trials when every parameter is perturbed by a relative amount between $10^{-10}$ and $10^{-4}$, so hard instances form open sets. They share a structure: a bulk group of weight about $n$, one group that moves up by $0.02n$ to $0.08n$, about fifteen small groups, and a direction space spanned by $\mathbf e_1$ and two to four dense directions. For about five frames the bulk hardly moves while in each frame another light group is pushed in the wrong direction, and then $D$ falls by a factor $2$ to $5$ per frame. Random subspaces with $n\le3000$, two-group extremes and searches without warm starts gave at most $4$ to $7$ frames. Whole central paths of random LPs with $n\le400$, followed in the self-dual embedding ($\nu=n+1$) to accuracy $10^{-6}$, took $2.00$ frames per halving both for $T=\lceil\sqrt{n+1}\,\rceil$ and for $T=(n+1)/4$: hard instances are rare.

\begin{table}[ht]
\caption{Largest number of frames per halving found by adversarial search against the original update, until $D\le\frac1{100}$. Every count was confirmed in $40$-digit and in $60$- to $100$-digit arithmetic.}\label{tab:adv}
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n$ & $10^4$ & $10^5$ & $10^6$ & $10^7$ & $10^8$ & $10^9$\\
\midrule
$T=\lceil\sqrt n\,\rceil$ & 6 & 8 & 13 & 13 & 12 & 12\\
$T=\lceil n^{1/3}\rceil$ & 9 & 11 & 17 & 20 & 22 & 29\\
\bottomrule
\end{tabular}
\end{table}

At $T=\lceil n^{1/3}\rceil$ the count grows steadily. At $T=\lceil\sqrt n\,\rceil$ the search, which is thin at $n=10^9$, does not separate a constant from a slow growth.

\paragraph{Modified updates.} \autoref{tab:variants} reports six frame updates on $68$ of the hardest instances of the search, with $n$ from $10^4$ to $10^8$. Clipping the update factor to $[(2T)^{-1/2},(2T)^{1/2}]$ is best on these instances: in one dimension a frame moves a coordinate with a large ratio by about the factor $\sqrt{2T}$, so the clip costs little progress and stops the large moves in the wrong direction.

\begin{table}[ht]
\caption{Frames of six updates on $68$ hard instances found against the original update ($n$ from $10^4$ to $10^8$, $T=\lceil\sqrt n\,\rceil$ and $T=\lceil n^{1/3}\rceil$, double precision), until $D\le\frac1{100}$.}\label{tab:variants}
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
frame update & mean & maximum\\
\midrule
original & 10.7 & 20\\
damped, $d\circ\xi^{1/2}$ & 13.6 & 18\\
best residual among $t\in\{T/8,T/4,T/2,T\}$ & 10.7 & 20\\
Halpern restarted once in the frame & 8.8 & 15\\
clip at $2T$ & 9.3 & 13\\
clip at $\sqrt{2T}$ & 4.4 & 6\\
\bottomrule
\end{tabular}
\end{table}

A search aimed at the clipped update itself, at $n$ from $10^4$ to $10^9$ and with every count recomputed in $30$- to $40$-digit arithmetic, defeats it (\autoref{tab:clip}). One instance at $n=10^9$ needs $11$ clipped frames and $6$ original frames, and one at $n=10^8$ needs $10$ clipped frames and $4$ original frames. After an excursion in the wrong direction the clipped update returns by at most a factor $\sqrt{2T}$ per frame, and an alternation of period two repeats the excursion. The clipping factors $\frac12\sqrt{2T}$, $2\sqrt{2T}$ and $(2T)^{1/3}$ are also defeated by searches aimed at them.

\begin{table}[ht]
\caption{Largest number of frames found by a search aimed at the update clipped at $\sqrt{2T}$, until $D\le\frac1{100}$. Every count was recomputed in $30$- to $40$-digit arithmetic.}\label{tab:clip}
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$n$ & $10^4$ & $10^6$ & $10^8$ & $10^9$\\
\midrule
$T=\lceil\sqrt n\,\rceil$ & 5 & 6 & 10 & 11\\
$T=\lceil n^{1/3}\rceil$ & 7 & 13 & 16 & 18\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The chain.} \autoref{tab:chain} replays the chain of \autoref{sec:chain} with $L=8T$ and $T=\lceil\sqrt n\,\rceil$, where $n$ is the number of nonzero rows for $s$ sites, in double precision with the exact group reduction. The centres agree with \autoref{lem:far}: for $s=4$ the values $y_j/S$ are $1.99$, $1.74$, $1.49$ and $1.24$. The original update needs exactly $s+1$ frames for $s=2,\dots,7$: the change of the centre crosses about one site per frame. The clipped update needs one frame more where it was computed; for $s=3$ and $s=6$ the clipped runs were attempted, and the double-precision computation of the centre failed. The proof of \autoref{thm:frames} allows $O(\log n)$ sites per frame and is therefore weaker than what the computation shows at these sizes. The method of \autoref{thm:box} with the box of \autoref{prop:chainbox} needs one frame.

\begin{table}[ht]
\caption{Frames on the chain with $L=8T$, $T=\lceil\sqrt n\,\rceil$, until $D\le\frac1{100}$, double precision. A dash means not computed.}\label{tab:chain}
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$s$ & $n$ & $T$ & original & clipped at $\sqrt{2T}$ & box $[C,12C]$\\
\midrule
2 & $1.03\cdot10^9$ & 32161 & 3 & 4 & --\\
3 & $5.25\cdot10^9$ & 72481 & 4 & -- & --\\
4 & $1.66\cdot10^{10}$ & 128961 & 5 & 6 & 1\\
5 & $4.06\cdot10^{10}$ & 201601 & 6 & 7 & --\\
6 & $8.43\cdot10^{10}$ & 290401 & 7 & -- & 1\\
7 & $1.56\cdot10^{11}$ & 395361 & 8 & -- & 1\\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion and open problems}\label{sec:discussion}

\paragraph{Scope.} All lower bounds are for deterministic algorithms in exact arithmetic. \autoref{thm:frames} and \autoref{prop:exact} concern the frame method with interval rules and inner steps with nonnegative weights, started at the exact old centre; they say nothing about extrapolation with negative weights, new anchors or a different state carried across frames, and they are not oracle lower bounds. Their chains are learned by the Jordan closure of the old projection (\autoref{prop:jordan}), so they do not extend to methods that choose their probes freely. The black-box lower bounds of \autoref{sec:oracle} use real directions chosen in response to the queries. They do not cover algorithms that read the entries of $\cA$ or of factorizations, which solve the hard instances (\autoref{sec:factors}), nor randomized algorithms: random probes learn the hard families with a constant factor more queries than the deterministic bounds allow (\autoref{prop:random}), so these families give no randomized lower bound of the same order. \autoref{thm:tradeoff} concerns SDPs; for LPs we only bound the old metric.

\paragraph{Constants.} All bounds are asymptotic, and the thresholds that the proofs need are far beyond practical sizes. With $L=\lceil8\max\{T,n^{1/3}\}\rceil$ and $T=\lceil\sqrt n\,\rceil$, the estimates in the proof of \autoref{thm:frames} force a second frame from $n=2^{61}$ on and seven frames at $n=2^{72}$; with the constant $256$ in place of $8$ they force two frames at $n=2^{72}$. With $Q=\lceil\sqrt n\,\rceil$, construction A of \autoref{thm:tradeoff} needs $n\ge1.4\cdot10^{26}$, $5.7\cdot10^{26}$ and $1.4\cdot10^{28}$ for $F=1,2,10$, and construction B needs $n\ge2.9\cdot10^{20}$, $4.6\cdot10^{21}$ and $2.9\cdot10^{24}$. The estimates of \autoref{thm:lp} need $s$ of order $10^{36}$ to $10^{42}$, that is $n$ of order $10^{58}$ to $10^{67}$. The reconstruction of \autoref{prop:knownpad} needs $n\ge16$. In the other direction, \autoref{thm:box} gives $\lceil2/\eta\rceil$ frames from $n=10^4$ on, and \autoref{prop:chainbox} gives three frames from $n=5\cdot10^{12}$ on. The experiments of \autoref{sec:experiments} show the wrong-direction cascades and the failure of clipping at $n$ between $10^4$ and $10^9$, and the slow propagation along the chain at $n$ up to $1.6\cdot10^{11}$.

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{Randomized algorithms.} Is there a randomized lower bound for scale prediction in the projection model? Random probes learn every hard family of this paper with $O(\dim\cU)$ queries (\autoref{prop:random}), so a randomized lower bound needs instances with $\dim\cU$ much larger than the query budget.
\item \emph{Explicit input.} Can an algorithm that reads the constraint matrix of a dense SDP compute a prediction of width $n^{1/2-\eta}$ with $O(1)$ factorizations and the arithmetic of $\widetilde O(\sqrt n)$ cheap iterations? By \autoref{thm:box} this would give long steps with $O(1)$ factorizations and $O(\sqrt n)$ iterations each, and SDPs with $m=\Theta(n^2)$ constraints in time $m^{9/4+o(1)}$ without inverse maintenance.
\item \emph{Linear programs.} What is the metric--query trade-off for LPs, where all metrics are diagonal? \autoref{thm:lp} gives $\Omega(n^{2/3})$ queries for the old metric alone.
\item \emph{Frames from freely chosen probes.} Is there a frame method that chooses its probes freely, with $O(\log\log n)$ frames and $\widetilde O(\sqrt n)$ iterations on all LPs? Such a method needs more than one metric by \autoref{thm:lp}.
\end{enumerate}

\paragraph{Methodology.} This paper was produced with AI systems under the direction of the author. The lower-bound constructions and their proofs (Sections~\ref{sec:frames} and~\ref{sec:oracle}), the positive results of \autoref{sec:escape}, and the results for explicit input and readable factorizations were found by GPT-6.3 Astra Pro (OpenAI) in a collaboration directed through the author's account. Claude (Anthropic), used through Claude Code, posed the questions, ran the experiments and the adversarial searches, derived the explicit constants and thresholds, organized independent checks of the proofs by separate instances, and wrote the text. No independent human expert has checked the proofs.

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}